\makeatletter
\def\input@path{{siam/}}
\AddToHook{class/siamart251216/before}{\let\@currpath\@empty}
\makeatother
\IfFileExists{siamart251216.cls}{
  \documentclass[hidelinks,onefignum,onetabnum]{siamart251216}
}{
  \documentclass[10pt]{article}
  \usepackage[letterpaper,textwidth=400bp,textheight=638bp,headheight=13pt]{geometry}
  \usepackage{amsmath,amsthm}
  \usepackage[hidelinks]{hyperref}
  \usepackage[nameinlink,noabbrev]{cleveref}
  \newcommand{\headers}[2]{}
  \newenvironment{keywords}{\par\noindent\small\textbf{Key words.} }{\par}
  \newenvironment{MSCcodes}{\par\noindent\small\textbf{MSC codes.} }{\par\medskip}
  \newtheorem{theorem}{Theorem}[section]
  \newtheorem{lemma}[theorem]{Lemma}
  \newtheorem{corollary}[theorem]{Corollary}
  
  \crefname{theorem}{Theorem}{Theorems}
  \crefname{lemma}{Lemma}{Lemmas}
  \crefname{corollary}{Corollary}{Corollaries}
  \crefname{proposition}{Proposition}{Propositions}
  \numberwithin{equation}{section}
  \newcommand{\partbreak}{}
  \newcommand{\preprintbookmark}{\addcontentsline{toc}{section}}
  \date{}
}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsfonts,amssymb,booktabs,microtype,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\definecolor{ink}{HTML}{162B3D}
\definecolor{sea}{HTML}{006B69}
\definecolor{rust}{HTML}{A13D18}
\definecolor{muted}{HTML}{465D71}
\newcommand{\R}{\mathbb R}
\newcommand{\ey}{e_y}
\newcommand{\step}{\varepsilon}
\newcommand{\NAND}{\operatorname{NAND}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\sharpP}{\#\mathsf P}
\newcommand{\ud}{u}
\newcommand{\vv}{v}

\providecommand{\partbreak}{\clearpage}
\providecommand{\preprintbookmark}[1]{}
\headers{Billiard Ball Computers}{Alec Shelley}
\title{Billiard Ball Computers}
\author{Alec Shelley\thanks{Department of Applied Physics, Stanford University, Stanford, CA, USA.}}
\hypersetup{pdfauthor={Alec Shelley},pdftitle={Billiard Ball Computers},
  pdfsubject={The complexity of collision prediction for identical hard balls}}
\begin{document}
\raggedbottom
\maketitle
\begin{abstract}
What can a single billiard shot compute?
We study elastic collisions of identical disks moving freely in the plane, with only the cue ball initially in motion.
First, for finitely many disks with rational initial data, deciding whether the cue ball collides at least twice by time one is PSPACE-hard.
Second, we construct a fixed infinite array that simulates a universal Turing machine.
In both constructions, the cue ball's starting position encodes the input.
It hits a designated disk if and only if the machine halts, so predicting this collision is undecidable.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Imagine breaking a rack of pool balls. Will balls 4 and 15 collide, as they do in \cref{fig:break}?
Suppose we can choose how many balls to use, where to place them, and how to strike the cue ball.
What can we compute by watching just one pair?

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.366cm,y=.366cm,line cap=round,line join=round,
   track/.style={draw=ink!68,line width=.48pt,densely dashed},
   pics/bball/.style args={#1}{code={
       \pgfmathtruncatemacro{\hue}{mod(#1,8)}
       \def\pigment{ink}
       \ifcase\hue\relax\or\def\pigment{orange!85!yellow}\or\def\pigment{blue!64!ink}\or
       \def\pigment{red!82!ink}\or\def\pigment{violet!78!ink}\or\def\pigment{orange!90!red}\or
       \def\pigment{sea}\or\def\pigment{rust!82!ink}\fi
       \fill[ink!15] (.07,-.08) circle[radius=.51];
       \ifnum#1=0 \fill[white] (0,0) circle[radius=.5];
       \else
         \fill[\pigment] (0,0) circle[radius=.5];
         \ifnum#1>8
           \begin{scope}\clip (0,0) circle[radius=.5];
             \fill[white] (-.52,.28) rectangle (.52,.53) (-.52,-.28) rectangle (.52,-.53);
           \end{scope}
         \fi
         \fill[white] (0,0) circle[radius=.302];
         \node[inner sep=0pt,font=\sffamily\bfseries\fontsize{4.65}{4.65}\selectfont] at (0,0) {#1};
       \fi
       \draw[ink,line width=.28pt] (0,0) circle[radius=.5];
   }}]
\fill[sea!8] (-11.4,-5.08) rectangle (4.9,5.06);
\fill[sea!8] (5.45,-5.08) rectangle (21.75,5.06);
\draw[draw=ink,fill=orange!32,line width=.43pt] (-11.4,-.463)--(-7.52,-.313)--(-7.52,-.023)--(-11.4,.127);
\fill[ink] (-7.54,-.318) rectangle (-7.36,-.018);
\draw[-{Stealth[length=4pt]},ink,line width=.65pt] (-5.63,-.168)--(-1.03,-.168);

\pic at (-6.40000,-0.16800) {bball=0};
\pic at (0.03200,0.01400) {bball=1};
\pic at (0.95400,-0.51400) {bball=3};
\pic at (0.98700,0.53900) {bball=10};
\pic at (1.90700,-1.09700) {bball=12};
\pic at (1.86900,-0.03800) {bball=8};
\pic at (1.93100,1.05800) {bball=6};
\pic at (2.85800,-1.61500) {bball=13};
\pic at (2.83000,-0.58300) {bball=4};
\pic at (2.84700,0.56100) {bball=15};
\pic at (2.83300,1.68400) {bball=7};
\pic at (3.80700,-2.22600) {bball=2};
\pic at (3.79100,-1.12800) {bball=14};
\pic at (3.78600,0.03400) {bball=5};
\pic at (3.82900,1.07200) {bball=11};
\pic at (3.77700,2.19100) {bball=9};

\begin{scope}[shift={(13,0)}]

\draw[track] (-6.40000,-0.16800)--(-0.95130,-0.16800)--(-0.63492,-1.87730);
\draw[track] (0.03200,0.01400)--(0.11443,0.02926)--(-1.33270,2.55814);
\draw[track] (0.95400,-0.51400)--(1.01025,-0.55040)--(1.03954,-0.59949)--(-0.41046,-3.12770);
\draw[track] (0.98700,0.53900)--(1.05394,0.57763)--(0.99392,0.68720);
\draw[track] (1.90700,-1.09700)--(1.97895,-1.13827)--(1.92108,-1.24497);
\draw[track] (1.86900,-0.03800)--(2.02461,0.05485)--(1.84036,0.13579);
\draw[track] (1.93100,1.05800)--(2.00309,1.09748)--(0.95012,2.63709);
\draw[track] (2.85800,-1.61500)--(2.94596,-1.66270)--(2.96301,-1.68964)--(1.97200,-3.24906);
\draw[track] (2.83000,-0.58300)--(2.81749,-0.63221);
\draw[track] (2.84700,0.56100)--(2.91190,0.51974)--(2.97626,0.54967)--(3.07641,0.38617)--(3.12693,0.37332);
\draw[track] (2.83300,1.68400)--(2.89212,1.72519)--(2.64017,2.20381);
\draw[track] (3.80700,-2.22600)--(7.11488,-4.32815);
\draw[track] (3.79100,-1.12800)--(3.92548,-1.04291)--(5.85535,-2.22040);
\draw[track] (3.78600,0.03400)--(3.92440,-0.04291)--(6.04037,1.17680);
\draw[track] (3.82900,1.07200)--(6.12636,2.47920);
\draw[track] (3.77700,2.19100)--(7.61706,4.21244);
\pic at (-0.63492,-1.87730) {bball=0};
\pic at (-1.33270,2.55814) {bball=1};
\pic at (-0.41046,-3.12770) {bball=3};
\pic at (0.99392,0.68720) {bball=10};
\pic at (1.92108,-1.24497) {bball=12};
\pic at (1.84036,0.13579) {bball=8};
\pic at (0.95012,2.63709) {bball=6};
\pic at (1.97200,-3.24906) {bball=13};
\pic at (2.81749,-0.63221) {bball=4};
\pic at (3.12693,0.37332) {bball=15};
\pic at (2.64017,2.20381) {bball=7};
\pic at (7.11488,-4.32815) {bball=2};
\pic at (5.85535,-2.22040) {bball=14};
\pic at (6.04037,1.17680) {bball=5};
\pic at (6.12636,2.47920) {bball=11};
\pic at (7.61706,4.21244) {bball=9};

\end{scope}
\node[anchor=west,font=\sffamily\footnotesize] at (-11.2,4.03) {The break};
\node[anchor=west,font=\sffamily\footnotesize] at (5.65,4.03) {After 17 collisions};
\end{tikzpicture}
\caption{A simulated break, with unit diameter and cue speed one. The dashed paths trace the centers through time \(15\). Balls 4 and 15 meet on the seventeenth collision.}
\label{fig:break}
\end{figure}

All balls have unit mass and unit diameter. They move freely without rails, friction, or spin. All collisions are elastic. Only the cue ball moves initially.

The class \(\PSPACE\) consists of decision problems solvable using polynomial space.
Our first main result shows that we can encode any such problem in the collision history of finitely many pool balls.
For inputs of a given length, only the cue ball's starting point varies. We ask whether it collides twice.

\begin{theorem}\label{thm:break}
Fix \(L\in\PSPACE\). Given \(1^n\), \(n\ge1\), a polynomial-time algorithm places polynomially many identical disks at rest in the plane, marks one as the detector and specifies the velocity of the cue ball. All data are rational with polynomial bit length.

For an \(n\)-bit word \(w\), let \(j\) be its value in binary. Launch the cue ball from \((j,0)\) with this velocity. The cue ball hits the same disk first on every shot. If \(w\in L\), its only further collision by time $1$ is with the detector. Otherwise it never collides again.
\end{theorem}

Every problem in \(\PSPACE\) reduces to deciding whether a quantified Boolean formula is true \cite[Theorem~8.9]{Sipser}.
We store a bit for each quantifier in the spacing of a row of disks. The rows evaluate the formula for each input in turn. The cue ball's starting position determines which answer reaches the detector.
Appendix~\ref{sec:algorithm} shows how to predict the marked collision in polynomial space under precision assumptions met by our construction.

Our second main result shows that a fixed, countably infinite array can simulate any Turing machine.
Only the cue ball's starting position changes.

\begin{theorem}\label{thm:array}
There exist a positive integer \(A\) and a fixed array of identical disks at rest in the plane, one marked as the \emph{detector}.
Given a closed disk \(D\) with rational center and radius, an algorithm lists all disk centers in \(D\) as pairs of rational numbers.

We can encode any Turing machine \(M\) and input \(w\) in polynomial time as a positive integer \(n\) with the following property:
An identical cue ball launched from \((nA,0)\) with velocity \((0,-1)\) hits the detector if and only if \(M\) halts on \(w\).
\end{theorem}

The simulation in \cref{sec:tape,sec:plane} assumes only the existence of a universal Turing machine \cite[section~4.2]{Sipser}.
Resting disks form its tape. The cue ball writes a one by knocking a disk away and reads the bit by returning to that spot.

Given an algorithm for a yes-or-no problem, let \(M\) run it and halt on yes but loop forever on no.
The cue ball then hits the detector exactly when the answer is yes.

In our planar construction the arrangement of disks varies from place to place.
In three dimensions we can build a universal billiard ball computer by making just two changes to a periodic array.
\Cref{fig:architecture} shows a few sites in one cubic unit cell.

\begin{theorem}\label{thm:periodic}
There exist a rational unit vector \(v\) and an array of identical balls at rest in \(\R^3\) with rational centers and integer period \(A>0\) along each coordinate axis.
Remove one specified ball and add a detector at a fixed rational point.

We can encode any Turing machine \(M\) and input \(w\) as a positive integer \(n\) in polynomial time.
An identical cue ball launched from \((nA,0,0)\) with velocity \(v\) hits the detector if and only if \(M\) halts on \(w\).
\end{theorem}

\Cref{sec:periodic} gives a self-contained geometric construction for the same machine.
We arrange for each ball knocked off the tape to strike a periodic copy of itself head-on. Its momentum then passes from copy to copy, away from the computation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x={(2.641cm,-0.752cm)}, y={(1.715cm,1.158cm)}, z={(0.000cm,2.830cm)},
  line join=round,line cap=round,draw=ink,text=ink,font=\small]
  \draw[muted!75,dash pattern=on 2pt off 1.6pt,line width=.42pt]
    (0,0,0)--(0,1,0)--(1,1,0) (0,1,0)--(0,1,1);
  \draw[ink!90,line width=.58pt]
    (0,0,0)--(1,0,0)--(1,1,0)--(1,1,1)--(0,1,1)--(0,0,1)--cycle
    (0,0,1)--(1,0,1)--(1,1,1) (1,0,1)--(1,0,0);
  \foreach \a/\b/\c/\face in {
    0.28/0.10/0.02467/0, 0.29/0.90/0.02500/0, 0.45/0.38/0.02450/0,
    0.76/0.15/0.02467/0, 0.82/0.57/0.02550/0, 0.88/0.90/0.02517/0,
    0.10/0.10/0.97450/1, 0.17/0.47/0.97467/1, 0.19/0.86/0.97483/1,
    0.53/0.70/0.97467/1, 0.69/0.12/0.97550/1, 0.71/0.89/0.97517/1}{
    \coordinate (site) at (\a,\b,\c);
    \coordinate (foot) at (\a,\b,\face);
    \draw[muted!85,line width=.4pt] (foot)--(site);
    \draw[muted!85,line width=.4pt] ([xshift=-.85pt]foot)--([xshift=.85pt]foot);
    \fill[sea] (site) circle[radius=1.08pt];
  }
  \path (0,0,0)--node[left] {\(A\)} (0,0,1)
        (0,0,0)--node[below] {\(A\)} (1,0,0)
        (1,0,0)--node[below right,inner sep=1.3pt] {\(A\)} (1,1,0);
\end{tikzpicture}
\caption{A unit cell of the periodic array. Dots mark a few representative centers. The short vertical lines show their distances to the nearer horizontal face, about \(A/40\).}
\label{fig:architecture}
\end{figure}

\subsection{Related work}
A billiard ball computer can represent a bit by the presence or absence of a ball at a given place and time.
In the model of Fredkin and Toffoli \cite[section~6]{FT}, collisions between balls implement logic gates.
Fixed walls called \emph{mirrors} reflect the balls elastically and guide them between gates.
Zhang \cite{Zhang} used counting gates to reduce the number of mirrors in certain circuits.

How many balls have to move? Demaine et al.\ \cite[sections 6--7 of the preprint]{DHHL} proved that deciding whether a ball ever reaches a target in this model is \(\PSPACE\)-hard even if at most two balls move at once.
They ask whether one moving ball suffices throughout. In \cref{thm:break} only the cue ball moves \emph{initially}. The break can set many balls in motion.

Without mirrors, how many collisions can \(n\) identical balls undergo in free space?
For binary collisions at distinct times, Vaserstein \cite{Vas} and Gal'perin \cite{Gal} proved finiteness for each trajectory. Burago, Ferleger, and Kononenko \cite[Theorem~1.3]{BFK} gave a bound depending only on \(n\).
In the plane, Burdzy \cite[Theorem~1.1]{Burdzy} obtained the upper bound \(n^{O(n)}\), improved to \((\log n)^{O(n)}\) in the author's recent preprint \cite[Theorem~1]{Shelley}.

The lower bounds suggest how to sustain a long computation.
For \(n\ge3\), Burdzy and Duarte \cite[Theorem~1.1]{BDlower} constructed planar examples with more than \(n^3/27\) collisions.
Burago and Ivanov \cite[Theorem~1.1]{BI} obtained at least \(2^{\lfloor n/2\rfloor}\) collisions in three dimensions. Qiu \cite[Theorem~1]{Qiu} recently achieved the same bound in the plane.
We turn Qiu's doubling construction \cite[Lemma~2]{Qiu} into a clock.
Following Burago and Ivanov \cite[Lemmas 2.2, 3.3, 3.4, and 3.7]{BI}, we pass from billiards in tangent cones to actual disks. We need explicit error bounds to specify the shot in polynomial time.

Prediction problems also arise for particles subject to pairwise forces \cite{RT} and rigid bodies with frictional linkages \cite{RS}.
Even a single trajectory can encode a computation.
Adejoh et al.\ \cite{Pinball} simulated a machine with two stacks using a pinball and obstacles including moving walls. Miranda and Ramos \cite{MR} obtained universal computation with a point particle reflecting off a fixed planar boundary.
In \cref{thm:array} every collision involves the cue ball, and it hits each other disk at most once.

Durand-Lose \cite{DL} showed how billiard balls can simulate reversible cellular automata. Margolus \cite{Margolus} built universal cellular automata from collisions of soft spheres.
Bennett \cite{Bennett} observed that an infinite gas of hard balls in a periodic array of fixed mirrors can perform universal computation.
In \cref{thm:periodic} every ball in the repeating pattern is free to move. The same array and launch velocity serve every program and input.

\smallskip
\Crefrange{sec:circuit}{sec:launch} prove \cref{thm:break} for finite systems.
Readers interested in infinite arrays can start with the tape construction in \cref{sec:tape} and then turn to \cref{sec:plane} for \cref{thm:array} or \cref{sec:periodic} for \cref{thm:periodic}.

\section{How the finite computer works}\label{sec:circuit}

Will the cue ball collide at all? Before the first collision it moves along a line and every other ball stands still. Minimizing a quadratic for each ball answers the question in polynomial time, either with or without a deadline. By \cref{thm:break}, asking about the cue ball's \emph{second} collision is \(\PSPACE\)-hard in both cases.

After the first collision the cue ball coasts while the other disks compute. To see how a single shot can select one answer, imagine a row of disks that reports a bit every second. We send a pulse toward the row. Its arrival time selects the bit, and that bit determines whether a signal travels back to the cue ball. The same rows process all inputs of a given length, in order.

We first describe this calculation in terms of the distances between disks. We then realize the prescribed changes in distance by elastic collisions. Finally we show how the break sets the disks in motion and how to adjust just the arrival time of the pulse.

\subsection{One bit per quantifier}\label{sec:qbf}

Fix \(L\) and \(n\). We want one formula with \(n\) free variables whose value on each word \(w\) is its membership bit. We recall why the reduction in \cite[Theorem~8.9]{Sipser} has this form. Give a polynomial-space decider a unique accepting configuration and allow waiting. To test reachability in at most \(2^i\) steps, guess a midpoint and universally choose which half to verify. Recurse on just this half. Polynomially many levels suffice since the configurations have polynomial length. A polynomial-size circuit computes the endpoints of the selected subproblem from the guesses, the choices and the input bits. At the bottom it tests equality or one legal step. The input bits remain free throughout.

Put existential quantifiers for the circuit gate values at the end of the prefix. Clauses of size at most three enforce each gate and the required output. Insert unused variables so the quantifiers alternate, starting with \(\exists\) and ending with \(\forall\). Write \(k\ge2\) for the resulting even number of quantifiers.

Set \(\NAND(a,b)=1-ab\) for bits. We can eliminate the quantifiers two at a time because
\[
 \NAND\big(\NAND(a,b),\NAND(c,d)\big)=(a\land b)\lor(c\land d).
\]
Here \(a,b,c,d\) are the values for the last two variables in the order \(00,01,10,11\). We use one row per quantifier, feeding the answer of each row into the next.

\subsection{Four visits to the same row}\label{sec:visits}

A row stores a bit \(r\), initially one. On input \(x\) we can read \(\NAND(r,x)\) using the old bit. The row flips its bit on a zero and keeps it on a one. Send the inputs \(a,b,a,b\) and read only on the second visit.

\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Visit & 1 & 2 & 3 & 4\\
\midrule
Input & \(a\) & \(b\) & \(a\) & \(b\)\\
Bit before & \(1\) & \(a\) & \(a\oplus(1-b)\) & \(b\)\\
Report & & \(\NAND(a,b)\) & &\\
\bottomrule
\end{tabular}
\end{center}

After the first visit the stored bit is \(a\), so the second visit gives the desired NAND. The number of zero inputs in the four visits is even. After four visits the bit is one again.

For each word run \(4^k\) rounds. Write the round number, starting at zero, in base four with \(k\) digits. Use the low bit of each digit as the value of the corresponding quantified variable. Evaluate the part of the formula following the quantifiers, called the \emph{matrix}, in every round. For a fixed prefix the innermost row sees \(a,b,a,b\). Its reports in turn have the same pattern for the next row, as shown in \cref{fig:visits}. Induction leaves one answer per word.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small\sffamily,x=.52cm,y=.6cm,>=Stealth]
\foreach \a/\b/\p in {0/1/0,1/5/1,2/9/0,3/13/1}{
  \draw[muted!50] (4*\a-.46,1.63) rectangle +(3.93,.8);
  \foreach \i in {0,1,2,3}{
    \pgfmathtruncatemacro{\j}{mod(\i,2)}
    \node[ink] at ({4*\a+\i},2){\(\p\j\)};
  }
  \draw[sea,->] (\b,1.63)--(\b,.77);
}
\node[sea] at (1,.4){\(a\)};
\node[sea] at (5,.4){\(b\)};
\node[sea] at (9,.4){\(a\)};
\node[sea] at (13,.4){\(b\)};
\draw[rust,->] (5,0)--(5,-.68);
\node[rust] at (5,-1.05){\(\NAND(a,b)\)};
\node[right] at (16.1,2){Assignments};
\node[right] at (16.1,.4){First row};
\node[right] at (16.1,-1.05){Second row};
\end{tikzpicture}
\caption{Two quantifiers take sixteen rounds. Each group of four visits gives one report from the first row. The second row reads the first two reports and uses the remaining two to restore its bit.}\label{fig:visits}
\end{figure}

We evaluate the matrix by a binary tree with a separate copy of each input occurrence. Balance the conjunction of clauses, push negations to the leaves, and pad shorter paths with \(x\land x\). Replace each AND or OR by two levels of NAND gates, duplicating inputs as needed. The tree has logarithmic depth, hence polynomial size, and all its leaves are at the same depth. Each leaf reads a binary digit of the round number or its negation. The low bits of the base-four digits supply the quantified variables. Above these \(2k\) bits the next \(n\) bits give the input word, with leading zeros allowed.

\section{Signals and memory}\label{sec:signals}

A moving ball striking a row of equal balls at rest passes its velocity down the row. Send the velocity back and the row can be used again. We encode a bit in the time between the two passages.

\subsection{Equations for the gaps}\label{sec:ideal}

Give each intended pair of disks a label \(e\).
It has a nonnegative gap \(g_e\) and a rate \(h_e=\dot g_e\).
In the ideal model all gaps are affine between hits.
When \(g_e=0\) and \(h_e^-<0\), the hit has impulse \(J=-h_e^-\) and acts by
\begin{equation}\label{impact}
       h_f^+=h_f^-+C_{fe}J,\qquad C_{ee}=2.
\end{equation}
Thus \(h_e^+=J\). The first index of \(C_{fe}\) is the receiver.
For instance, if \(C_{fe}=-1\), a unit hit on \(e\) decreases the rate of \(f\) by one.
In describing a device we will prescribe such rate changes as inputs. Each will come from a hit on another label, with the indicated coefficient. We call a prescribed change a \emph{kick}. Unspecified entries are zero.
We allow ties only between labels with zero coefficients in both directions. Their updates commute.
The labels will be grouped into rows. Between rows all influences go from earlier to later rows. Within a row neighboring labels affect each other.

In a \emph{row}, label \(i\) joins vertices \(i-1,i\) for \(1\le i\le N\).
Consecutive labels have coefficient \(-1\) in both directions, with no other off-diagonal entries within the row.
Introduce ordered scalar positions \(z_0,\ldots,z_N\) with \(z_i-z_{i-1}=g_i\).
Swapping the velocities of \(z_{i-1},z_i\) negates \(h_i\) and adds its old value to each neighboring rate, exactly as in \eqref{impact}.
Until the next external input we can therefore recover the motion by sorting the freely continued scalar positions.

These are the auxiliary trajectories of Burago and Ivanov \cite[sections 2--3]{BI} with a factor of two absorbed into the coefficients. We will build all the kicks from collisions. The scalar points help us solve the equations and need not coincide with disk centers.

\subsection{Sending a bit}\label{sec:sweep}

A kick of \(-a\) on the first gap adds \(a\) to the velocity of the leftmost point. The same kick on the last gap adds \(-a\) to the velocity of the rightmost point.

Start at rest. At relative times \(-W,W\) kick the first gap by \(-1\), and at time zero kick the last by \(-2\). Suppose the sum of the gaps is less than \(W\). One point travels right at speed one, passes all others and reverses at zero. It returns to its initial position and stops. Label \(j\) is hit twice with unit impulse, at
\[
                  \pm(W-S_j),\qquad S_j=g_1+\cdots+g_j.
\]
We call the two passages a \emph{sweep}. A signal of width \(W\) means two unit hits at times \(\pm W\) about a specified center. The widths for bits zero and one are \(A\) and \(A+d\), with \(0<10d\le A\) and \(A+d\le17/16\).

\subsection{Reading a signal}\label{sec:reader}

At a junction we use the timing of two successive hits on a horizontal row to change the first gap of a vertical row. Whether the gap has changed by the time the vertical sweep reaches it determines the output bit.

At a vertex of a horizontal row let \(L,R\) be the two consecutive labels, in that order. Connect them to the first gap \(D\) of a vertical row with coefficients \(1/4,-1/4\). Suppose \(L,R\) receive unit hits in order, then \(R,L\) in reverse, with time spacing \(\eta=d/32\) in each pair. In the absence of a hit on \(D\), the added displacement rises from zero to \(d/128\), stays there, then returns to zero.

With time measured from the same center, run a width-two sweep on the vertical row. Put
\[
        H=A/2+7d/8,\qquad g_D=2-H,\qquad
        \sum_{e\ne D}g_e=3d/8,\qquad Y=A/2+d/2 ,
\]
where the sum is over the rest of that row. Without the displacement \(D\) hits at \(\pm H\), and the last gap at \(\pm Y\). If the rising ramp ends before \(-H\) and the return is its reflection in time, the first crossing is delayed by \(d/128\). The sweep proceeds with this much extra length on \(D\). Its output width is \(Y-d/128\), and the falling ramp restores the initial state.

If the displacement is supported strictly inside \((-H,H)\), it adds a nonnegative function to the reopened gap \(D\), vanishing before its return. All other gaps keep their usual motion. The output width is then \(Y\). If the reader is idle, the displacement alone makes no hit. These three cases let us transmit a bit or skip the visit. The common new parameters are
\[
                         A'=Y-d/128,\qquad d'=d/128 .
\]
They satisfy the same inequalities as \(A,d\). Distribute each unspecified positive sum of gaps evenly over the available labels.

\subsection{A NAND gate}\label{sec:nand}
Use one horizontal row and one reader for each internal node of the matrix tree. The inputs have common parameters \(A,d\) because the two subtrees have equal depth.

Kick the first horizontal gap by \(-1/2\) at each of the four incoming hits for \(x,y\). Kick the last gap by \(-2\) at the center. Give the first gap length \(d\), so both half kicks arrive before it closes. The first point travels at half speed for at most \(d\) time units, then at unit speed. Its line from then on is the average of the two lines it would follow for the individual inputs. The sweep behaves as one with width \(A+(x+y)d/2\), including the symmetric stop on the return. Choose cumulative gaps through \(L,R\) averaging \(A/2-d/8\) and differing by \(\eta\), and put total length \(A/8\) after \(R\). The mean width at the junction is
\[
                             A/2+d/8+(x+y)d/2 .
\]
Both outward hits precede \(-H\) precisely on \(11\). In every other case both ramps lie inside \((-H,H)\). Only \(11\) receives the short output, as required.

\subsection{A row that remembers a bit}\label{sec:storage}

The distance between the two outside scalar points will take one of two values. On each visit the input decides whether the points return to their original positions or exchange sides.

Use the same \(L,R,D\) and reader as in \cref{sec:reader}. Give the first horizontal gap two kicks of \(-1\) at times \(\pm(A+xd)\). Give the last gap two kicks of \(-1\) at \(\pm V\), where \(V=d/4\). The outside scalar points start at \(\pm S/2\), with
\[
                   S=A+V+e,\qquad e=(1-2r)d/16 .
\]
Fix the interior points in \([-d,d]\), including the extremes. Take consecutive interior points at \(-\eta/2,\eta/2\), so that the moving point crosses them at \(L,R\). The end gaps are positive since \(A\ge10d\).

\smallskip\noindent\textit{Input one.} The point from the left reaches the far end before \(-V\), waits from \(-V\) to \(V\) and returns. The mean width at the junction is \(A+d-S/2=H-e/2\). For \(r=1\) both outward hits precede \(-H\), and for \(r=0\) the ramps are inside. The bit is unchanged.

\smallskip\noindent\textit{Input zero.} The two moving points follow \(t+A-S/2\) and \(S/2-V-t\) until stopped on the opposite sides. They cross at time \(e/2\) and position \((A-V)/2>d\). Each interior point \(z\) is crossed at times
\[
                     e/2\ \pm\big((A-V)/2-z\big).
\]
The other moving point is to its right on both occasions, so these crossings have the same rank. Both ramps lie inside \((-H,H)\). The point from the left travels \(A+V\) units before stopping at time \(V\), and the point from the right travels as far before stopping at time \(A\). Their final separation is \(A+V-e\), flipping \(r\). The reader returns one. Thus in either case the report is \(\NAND(r,x)\). With \(N\) horizontal labels holding costs \(2N\) hits and flipping costs \(2N-1\), the latter including one crossing of impulse two.

Run the reader only on the second visit of each group of four. On all other visits the displacement dies away without a hit in the reader. Thus the next memory row receives precisely the reports in \cref{sec:visits}.

\section{Generating the visits}\label{sec:clock}

Call the time used so far \emph{schedule time}. We use \(T\) rounds, a power of two and a multiple of \(2^n4^k\). The centers are \(10+20j\), \(0\le j<T\). We start at \(1/101\) and end at \(20T-1/101\). Each memory row sees an arithmetic progression of centers. Every fourth center passes to the next row, starting with the second. We will choose \(T\) in \cref{sec:select}.

\subsection{Supplying a literal}\label{sec:literal}

For a digit that changes every \(B=2^r\le T/2\) rounds use a slow horizontal sweep of period \(40B\), center \(30B-3\) modulo the period and width \(10B+1\). Set \(A=1\), \(d=1/16\). Take cumulative lengths \(1-2d,1+2d\) through \(L,R\) and one further unit of length after \(R\). The two ramps are centered at \(20B-3,40B-3\). Each is at least seven time units in center distance from a fast read.

Use coefficients \(-1/4,+1/4\) into \(D\) and a total vertical length of one, starting with \(g_D=1/2\). The displacement between the ramps is \(-d\). Width-two sweeps in every fast round now produce \(1\) and \(1+d\), exactly the binary digit. For its negation reverse both signs and start with total length \(1-d\). Each sweep restores its starting lengths. The slow motion begins at \(20B-4\) and finishes at \(40B-2\). Thus the slow sweep fits even at the ends of the schedule. For example the least significant quantified digit uses \(B=1\), the next uses \(B=4\), and the lowest input digit uses \(B=4^k\). Each literal gets its own copy.

\subsection{Generating periodic kicks}\label{sec:pulse}

The times of all kicks still needed are fixed in advance. They consist of single pulses or symmetric pairs repeated with a fixed period. Here is how to produce exponentially many of them with logarithmically many rows.

Use a private clock for each fixed input, adapting Qiu's doubling step \cite[Lemma~2]{Qiu}. A stage has two consecutive labels \(a,b\). After an input the gaps are \(P/4,3P/4\) with rates \(-1,-1\). Direct substitution gives
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Time & Label & Impulse & Outgoing rates \\
\midrule
\(P/4\) & \(a\) & \(1\) & \((1,-2)\)\\
\(P/2\) & \(b\) & \(2\) & \((-1,2)\)\\
\(3P/4\) & \(a\) & \(1\) & \((1,1)\)\\
\bottomrule
\end{tabular}
\end{center}
At \(P\) the gaps are restored. A kick of \(-2\) to both rates starts another cycle. The two hits of \(a\) are half a period apart. With coefficient \(-2\) into each gap of the next stage they halve the period.

To obtain period \(q\), use \(s=\log_2 T+3\) stages of input periods \(2^s q,\ldots,2q\). Initialize the first stage as if it had received an input at \(\lambda\in[-q,0)\). Its next input would be after the last cut since \(q\ge10\) and \(2^s=8T\). Every later stage follows the phase given by its predecessor, extending its periodic pattern to the left to initialize at the first cut. Repeated quarter-period offsets give last outputs at \(\lambda+q/2\) modulo \(q\). Thus \(\lambda\) sets any required phase.

Two more single labels finish each clock. A unit hit with coefficient \(-2\) every \(q\) units makes a label with rates \(\pm1\) hit halfway between successive inputs. Use two such shifts for a single periodic pulse, choosing the phase of the stages to compensate. Give the last pulse the coefficient of the desired kick. For a pair at \(\pm W\) of period \(p\), use \(q=p/2\) and arrange that the first label hits at the centers and halfway between them. Give the second the gap \(\big||t|-W\big|\) at centered time \(-p/2\le t\le p/2\). This works whenever \(0<W<p/2\). All the starting gaps and rates follow by evaluation at the initial cut. Period reduction uses rational arithmetic on numbers of bit length polynomial in \(\log T\) and the bit lengths of the phases and widths.

All clock phases are dyadic. The end rounds and the slow sweeps stay away from both cuts. Neither cut meets a clock event. Fixed kicks reach positive gaps by the strict inequalities above. In a row all tied crossings involve distinct scalar points. Hence tied labels always have zero coefficients in both directions. No other gap vanishes at such a time.

\section{Selecting one answer}\label{sec:select}

The last memory row now has an answer every \(P=20\cdot4^k\) time units. These answers run through the words in binary order and repeat. Instead of reading them all, we send a single pulse down a column to the last memory row, as in \cref{fig:probe}. The time spent crossing its last gap tells us the answer. A second row carries this information to the detector. The goal is to vary just one initial gap, linearly in the integer specifying the input, while keeping every initial rate fixed.

\subsection{Reading the last row}\label{sec:probe}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=.74cm,font=\sffamily\small,>=Stealth]
\draw[ink,line width=1.3pt] (-5.5,0)--(2.7,0);
\draw[sea,line width=1.3pt,<-] (0,0)--(0,2) (0,3)--(0,4.3);
\draw[sea,thick,dotted] (0,2)--(0,3);
\draw[rust,line width=1.3pt] (0,1)--(-2,1) (-3.5,1)--(-6.5,1);
\draw[rust,thick,dotted] (-2,1)--(-3.5,1);
\draw[muted,thick] (-5.5,1)--(-5.5,2);
\foreach \x/\y in {-5.5/0,-4.5/0,-3.5/0,-2/0,-1/0,0/0,1/0,2/0,0/1,0/2,0/3,0/4.3,-1/1,-2/1,-3.5/1,-4.5/1,-5.5/1,-5.5/2}
\fill[ink] (\x,\y) circle(2.25pt);
\fill[rust] (-6.5,1) circle(3.3pt);
\node[above] at (-6.62,1.02){Cue};
\node[above] at (-5.5,2.09){Guard};
\node[above] at (-1.46,1.03){\(E_1\)};
\node[right] at (.07,3.62){\(P_0\)};
\node[right] at (.07,1.5){\(P_1\)};
\node[right] at (.07,.5){\(D\)};
\node[below] at (-.5,0){\(L\)};\node[below] at (.5,0){\(R\)};
\node[below] at (-3.35,0){Final memory};
\draw[rust,thick,->] (-2.8,2.72)--(-4.1,2.72);
\node[above] at (-3.45,2.73){Answer};
\end{tikzpicture}
\caption{The pulse travels down the column, crossing \(P_1\) and then \(D\). Their hits change the length of \(E_1\). The detector is the neighbor of the cue ball on the answer row. The guard opens their gap at a prescribed time.}\label{fig:probe}
\end{figure}

Use \(A,d,H\) for the parameters of the \emph{input} to the last memory row and its reading threshold. Put \(\Delta=d/128\) and \(g=3\Delta/2\). Replace the last vertical reader by a row running down to the junction of \(L,R\). Its first gap is \(P_0\) and its last two are \(P_1,D\). Give \(D\) length \(g\) and coefficients \(-1/4,+1/4\) from \(L,R\), reversing the usual signs. For a report \(x\) at center \(c\) (the second visit in a group) the displacement of \(D\) is
\[
              -(1-x)\Delta\qquad
                \text{on }[c-H-d/64,c-H+d/64].
\]
Here \(x\) denotes the NAND report of the last row. For a hold this follows from the ramp center \(c-H\pm d/32\) and half-width \(d/64\). On a flip both ramps occur later. At every time the displacement lies in \([-\Delta,0]\).

Send a point down at speed \(v\ge1\). The gaps strictly between \(P_0\) and \(D\) total \(d/512\). Choose the length of \(P_0\) so that \(P_1\) hits within \(d/1024\) of \(c-H\). Then \(D\) hits \((g-(1-x)\Delta)/v\) later. Indeed \(d/1024+g<d/64\). Both impulses equal \(v\). Afterwards \(D\) opens at speed at least \(v-1/4\) even during later ramps. The preceding gaps stay open since the point passes through the column only once.

Attach a leftward row \(E_1,\ldots,E_\ell\) at the common vertex of \(P_1,D\). Give \(E_1\) coefficients \(-1/8,+1/8\) from those labels. While it is already closing at speed one, the two impulses shorten the gap by
\[
                         \frac{g-(1-x)\Delta}{8}.
\]
Indeed the first impulse adds \(-v/8\) to the rate for the time just computed. The result is independent of both the trigger time and the incoming speed. The velocity returns to its old value.

\subsection{How the answer reaches the cue ball}\label{sec:guard}

From now on measure schedule time \(u\) from the initial cut. Let \(M\) be a power of two divisible by \(2^n\). Use \(T=2M4^k\) rounds of computation, with duration \(U_0=2MP-2/101\). We will read one report in the second half. The choice of \(M\) below leaves ample time between this report and the last round. Write \(\ell\) for the number of edges of the answer row.

Give \(E_1\) length \(U_0-2+g/8\) and rate \(-1\) at time zero. The other \(\ell-1\) gaps start at rest and total one. Put \(1/2\) on the last gap and split the remainder evenly. The selected pulse has passed through \(D\) before \(U_0-2\). By the displacement just computed, \(E_1\) is hit at
\[
                       U_0-2+(1-x)\Delta/8 .
\]
The unit impulse passes along the row. Its last edge would be hit at \(U_0-1+(1-x)\Delta/8\). At \(U_0-1+\Delta/16\) deliver a large positive kick to that edge. On acceptance it has already reopened. On rejection it turns away before closing. The preceding gap has already been hit in both cases, since its hit is half a unit before the prospective last hit.

We call the source of the last kick the \emph{guard}. The last gap joins the detector to the cue ball. It remains to ensure that it cannot close again, even long after the computation. We choose the strength of the guard in \cref{sec:protect}.

\subsection{A change of time}\label{sec:time}

To launch the computation from well-separated disks we want all gaps to be decreasing initially. A common change of time achieves this without changing the list of hits. For a positive integer \(\beta\) put
\begin{equation}\label{eq:project}
 t=\frac{u}{1+\beta u},\qquad
 G(t)=(1-\beta t)g(u),\qquad H_*=\frac{U_0}{1+\beta U_0}.
\end{equation}
An affine function \(b+u v\) becomes \(b+t(v-\beta b)\). At a hit its incoming and outgoing rates are multiplied by the same positive factor \(1+\beta u\), so \eqref{impact} still holds. For every gap except \(P_0\) and the guard choose the same \(\beta\ge1\) large enough that \(\beta g_i(0)-g_i'(0)\ge1\). This uses polynomially many bits since the starting gaps are positive rationals of polynomial bit length. We next arrange the same inequality on the two remaining gaps.

\subsection{Encoding an integer by one length}\label{sec:spacing}

The change of time creates a difficulty. The prescribed arrival times are equally spaced in \(u\), but we need a length linear in the input integer in the new coordinates. We let the answers repeat many times before reading one. The change of time is then nearly linear over one repetition.

In the first group of \(4^k\) rounds the report has center \(10+20(4^k-1)/3\), before subtracting the initial cut. Thus the desired time for \(P_1\) in that group is \(a=10+20(4^k-1)/3-H-1/101\), with \(0<a<P\). Choose \(M\) large enough that
\[
                   u_0=MP+a>4096(2^nP)^2/d .
\]
The desired time for word \(j\), \(0\le j<2^n\), is \(u_0+jP\). Since \(2^n\) divides \(M\), the report at index \(M+j\) is for word \(j\). Both \(\log M\) and the total number of clock stages per source are polynomial. The value of \(d\) depends only on the logical depths, so we choose \(M\) before building the clocks or fixing \(\beta\).

Put \(C_0=2(1+2\beta MP)\), \(r=1+\beta u_0\), and \(z=jP\). Choose the original sum of gaps preceding \(D\) and incoming speed
\[
         b_j=C_0(u_0/r+z/r^2),\qquad
         v_j=C_0-\beta b_j=C_0(r-\beta z)/r^2\ge1 .
\]
Use length \(b_j-d/512\) and rate \(-v_j\) on \(P_0\). All other gaps of the input column start at rest. Its initial rate in the new coordinates on \(P_0\) is \(-C_0+\beta d/512\), independent of the word. The trigger error is
\[
      \frac{b_j}{v_j}-(u_0+z)=\frac{\beta z^2}{r-\beta z}
                         \le \frac{2(2^nP)^2}{u_0}<d/1024 .
\]
Here \(r-\beta z\ge r/2\) and \(C_0\ge 2r\), which also give \(v_j\ge1\). Thus \(P_1\) is hit within the required tolerance. The only variable coefficient after \eqref{eq:project} is the intercept of \(P_0\), affine in \(j\). The constant term and the coefficient of \(j\) have polynomial bit length.

\section{A tree of possible contacts}\label{sec:packing}

We now assign one disk to each scalar point, identifying points at junctions. An edge of the resulting tree stands for a possible collision. We first draw the tree on the square grid. Later we change the angles slightly so every pair outside the tree is more than one diameter apart.

\subsection{Rows and clocks}\label{sec:grid}

Put \(G=s+8\), with \(s\) the number of stages in \cref{sec:pulse}. Use one horizontal row of \(7G\) edges per operation, including each literal. Its reader is a vertical row starting at vertex \(4G\), numbering from zero. A reader coming from below ends at vertex zero of the next horizontal row. The second input, when needed, comes from above to vertex one. Only the first gap of that row receives the kicks. A formula node takes two such inputs, a memory node one. At the last memory row use the column and answer row of \cref{sec:probe}. See \cref{fig:grid} for the ordinary connections.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.79cm,y=.57cm,font=\small\sffamily]
\draw[ink,very thick] (-6,-2)--(-1,-2) (-5,2)--(0,2) (-3,0)--(2,0);
\draw[sea,very thick,->,>=Stealth] (-3,-2)--(-3,0);
\draw[sea,very thick,->,>=Stealth] (-2,2)--(-2,0);
\draw[sea,very thick,->,>=Stealth] (0,0)--(0,-3.35);
\foreach \x/\y in {-3/-2,-2/2,-3/0,-2/0,0/0}
 \fill[ink] (\x,\y) circle(2.3pt);
\node[above] at (-4.75,2.1){Second input};
\node[below] at (-4.7,-2.05){First input};
\node[below right] at (.01,-.85){Reader};
\node[above] at (.85,.18){NAND};
\begin{scope}[shift={(5,-1)}]
\draw[ink,line width=1.4pt] (-1,0)--(1,0);
\draw[sea,line width=1.4pt] (0,0)--(0,3);
\draw[rust,line width=1.4pt] (0,1)--(1,1)--(1,2)--(2,2)--(2,3);
\foreach \x/\y in {-1/0,0/0,1/0,0/1,0/2,0/3,1/1,1/2,2/2,2/3}
\fill[ink] (\x,\y) circle(2.25pt);
\draw[muted,densely dashed] (1,0)--(1,1) (0,2)--(1,2);
\node[below] at (-.5,0){\(L\)};\node[below] at (.5,0){\(R\)};
\node[left] at (0,.5){\(D\)};\node[above] at (.5,1){\(k\)};
\node[right] at (1,1.5){\(v\)};
\node[above] at (1.25,3.03){Clock};
\end{scope}
\end{tikzpicture}
\caption{Two subtrees supply inputs to a NAND gate (left). At the start of a reader (right), \(k\) and \(v\) are the last two labels of a clock. Dashed segments join grid neighbors that must miss each other.}\label{fig:grid}
\end{figure}

Order the horizontal rows recursively, placing the lower subtree first, the row itself next and the upper subtree last. Give the rows heights in this order at spacing \(4G\). A node with one child uses the lower subtree. If the parent starts at \(x\), its lower and upper children start at \(x-4G\) and \(x+1-4G\), respectively. The grid is polynomial in size.

Trace a clock outward from its attachment. As in \cref{fig:grid}, alternate steps in two fixed perpendicular directions \(k,v,k,v,\ldots\). The first two steps are the two single labels of \cref{sec:pulse}, in reverse order. The next \(s\) are the \(a\) labels in reverse stage order. At the end of each \(a\) step put its \(b\) edge one step farther in the same grid direction. This puts the driving \(a\) of the preceding stage at their common vertex. Each clock fits within \(G\) in either coordinate.

At each horizontal end receiving fixed kicks put the first clock step up and the next away from the row. At the first interior vertex of an ordinary reader, start its width-two clock horizontally on the side of the negative horizontal coefficient into \(D\), then parallel to the reader heading away from the junction. At the penultimate vertex put the midpoint clock directed away from the other possible input, left for an upward reader, right for a downward one. Continue back alongside the column. The latter two clocks drive only the nearest end gap.

\smallskip\noindent\textit{Separation in the grid.} Clocks on different horizontal levels lie in disjoint bands of radius \(G+1\). At a level they are separated by their horizontal spacing, except for the two incoming clocks pointing away from one another on opposite sides. An incoming column crossing an intermediate level passes only rows in the intervening subtree of its child. For a parent at \(x\), these descendants start no farther right than \(x-8G+2\). Even their right clocks end by \(x-G+2+\lceil(s+2)/2\rceil+1<x-1\). Nested columns differ horizontally by at least \(4G-2\). These checks leave only local grid neighbors. Every attachment uses a new tree meeting the old graph at one vertex. This gives a tree of maximum degree three.

\subsection{The last row}\label{sec:drawing}

Put the last memory's reading junction at \((0,0)\). The preceding reader ends at \((-4G,0)\) with its clock going left. Earlier operations are at heights at most \(-4G\). The clock at the right end of the memory points up and right. Run the input column straight up from the junction and the answer row to the left at height one, as in \cref{fig:probe}. The guard is a single edge pointing up from the detector. Let \(m_0\) count the edges before adding the column, the answer row and the guard. All coordinates so far are bounded by \(m_0\) in absolute value. Give the column and the answer row \(100(m_0+1)\) edges each. Their length will determine the order in which we set the disks in motion.

The tree has polynomially many edges. The specified gap lengths fit these rows. At a reading junction the edge to its left is \(L\), the one to its right is \(R\). In a memory row it is the two interior points at the corresponding ranks that we put at \(-\eta/2,\eta/2\). Fill each remaining interval evenly.

\subsection{Angles and scales}\label{sec:angles}

How can an elastic collision transmit a signal in just one direction? The physical impulse acts symmetrically. Its effect on two gaps can nevertheless look very different when measured in their respective units.

Between collisions the disks move with constant velocities. At contact, the vector \(\nu\) from the center of ball \(i\) to that of ball \(j\) has length one. For incoming velocities \(v_i,v_j\) set \(J=(v_i-v_j)\cdot\nu\). A transverse collision has \(J>0\) and changes the velocities to
\begin{equation}\label{eq:rule}
            v_i-J\nu,\qquad v_j+J\nu .
\end{equation}

Write \(p\) for a drawing with all tree edges of unit length. For \(e=ij\) let \(a_e(p)\) be the row vector with blocks \(p_i-p_j,p_j-p_i\) at \(i,j\) and zeros elsewhere. The first variation of distance under a displacement \(X\) is \(a_e(p)X\). At a contact of \(e\), \eqref{eq:rule} reflects the stacked velocity \(V\) to \(V-(a_e(p)V)a_e(p)^\top\). In units \(s_e\) for the gap on \(e\), the coefficient of its impulse on \(f\) is therefore
\[
                   \frac{s_e}{s_f}a_f(p)\cdot a_e(p).
\]
For distinct edges with a common vertex the dot product is that of their outward unit rays. For disjoint edges it vanishes.

Let \(m\) be the number of edges. Count each clock stage as a row, each single clock label as its own row, and the guard as a source row. Assign level zero to source rows and otherwise one more than the largest driving level. For small rational \(\step>0\) give every edge \(e\) at level \(l\) scale \(s_e=\step^l\), and put \(s_*=\step^m\). For edge \(e\) driving \(f\), take their dot product to be \(\mu(b)\), with
\[
       b=C_{fe}s_f/s_e,\qquad
       \mu(b)=\frac{b}{1+b^2/4},\qquad
       \text{perpendicular component } \ \pm\frac{1-b^2/4}{1+b^2/4}.
\]
Use zero for a silent right angle. At a three-way junction prescribe both products with the transverse ray. Choose the perpendicular sign to match the grid. Ordinary straight continuations stay straight. Starting with any edge on its grid axis, this determines the drawing recursively. There is no closure constraint. Each angle changes by \(O(\step)\) and each center by \(O(m^2\step)\). Unit rays and centers have polynomial bit length if \(\step\) does.

\subsection{Pairs outside the tree}\label{sec:neighbors}

Grid points at distance at least \(\sqrt2\) stay more than a unit apart. We check three kinds of grid neighbors that are outside the tree.

\smallskip\noindent\textit{The dashed pairs in \cref{fig:grid}.} From a junction let \(f\) be the first step along the column, \(f'\) its continuation, \(k,v\) the clock steps there, and \(d_0\) the horizontal ray on the side of \(k\), if present. At the receiving end use the same names tracing the column backward. By the choice of side, \(f\cdot d_0\le0\). At the upper input it is zero. The continuation has \(k\cdot f'=0\), and \(f\cdot k,k\cdot v\ge s_*/2\). Thus
\[
 \begin{aligned}
 |f+k-d_0|^2-1&=2f\cdot k-2f\cdot d_0+|k-d_0|^2,\\
 |k+v-f'|^2-1&=2k\cdot v+|v-f'|^2 .
 \end{aligned}
\]
Both are at least \(s_*\). A missing comparison is simply omitted. Beyond these steps the clock is at least two grid steps from the column and row. At a free horizontal end it turns outward, so there is no such comparison.

\smallskip\noindent\textit{Within a clock.} Number the straight staircase steps for the \(a\) labels outward, with unit vectors \(u_j\). Consecutive steps have product \(\gamma=\mu(2\step)\) since their levels differ by one. Hence \(u_{j+2}=u_j\). The side ray for \(b\) at the end of step \(j\) is \(u_j-2\gamma u_{j+1}\), or just \(u_j\) on the last step. The side point is therefore \(1+2\gamma\) from the staircase point two steps later. These are the only extra unit neighbors. Indeed the sum of the two outward grid coordinates increases by one per step. A side point can neighbor only its own vertex or that later one, and consecutive side points differ by twice one axis minus the other.

\smallskip\noindent\textit{The answer row.} The additional neighbors in \cref{fig:probe} are the pairs at \((-i,0),(-i,1)\) for \(1\le i\le4G\).

Let \(f\) be the upward unit step from the junction, and \(p,e\) the leftward unit steps of the memory and answer rows over this range. Both are straight here because the two horizontal products at the memory junction are opposite and the other continuations are straight. At the two reading junctions the prescribed products have opposite signs and equal magnitudes, and all other intermediate vertices continue straight. The level of the input column is one greater than that of the memory. The answer is one level later still. Therefore
\[
      f\cdot p=-\mu(\step/4),\qquad f\cdot e=-\mu(\step/8).
\]
For each additional neighbor the scalar projection of the separation onto \(f\) is
\[
         f\cdot\big(f+i(e-p)\big)
         =1+i\big(\mu(\step/4)-\mu(\step/8)\big)>1+\step/16 .
\]

Thus every pair outside the tree is separated by at least \(1+s_*/20\) when \(\step\le (100m)^{-10}\). Also, for all \(e,f\),
\begin{equation}\label{eq:angles}
            \left|\frac{s_e}{s_f}\,a_f(p)\cdot a_e(p)-C_{fe}\right|\le 20\step^2 .
\end{equation}
For distinct rows this follows from \(|\mu(b)-b|\le |b|^3/4\) in the driving direction and the extra scale ratio in reverse. Along a row the two opposing rays deviate from a straight angle by \(O(\step)\), with product error at most \(20\step^2\).

\section{Following the computation with polynomial precision}\label{sec:precision}

We need the order of the collisions through the deadline and a guarantee that the cue ball cannot collide later. We first bound errors for arbitrary continuations of the ideal equations. Two features of the construction matter. Within a row collisions just exchange velocities. Between rows every influence goes forward.

\subsection{Products of the ideal updates}\label{sec:products}

Between inputs to a row every hit removes one inversion of its auxiliary velocities in spatial order. Thus at most \((m+1)^2\) hits occur in such an interval. If there are \(j\) hits in earlier rows, these give at most \(j+1\) intervals. Iterating over the rows bounds every legal ideal prefix, counting commuting hits separately, by
\[
                          L_*=(1+(m+1)^2)^m .
\]
This argument uses no observation deadline. It also applies to a subsystem closed under taking its inputs.

In the time coordinate of \eqref{eq:project} write the gaps on a free segment as \(b+tv\). A hit of \(e\) acts on \emph{both} \(b\) and \(v\) by
\[
                     M_e z=z-C_{\cdot e}z_e .
\]
Indeed \(b_e=-tv_e\) at the hit. Here \(C_{\cdot e}\) is the column of \eqref{impact}. The matrix is an involution. In the order of dependence it is block lower triangular. Within a row every product acts by permuting scalar velocities, then taking consecutive differences. Its maximum row sum norm is at most \(m\), since each new difference telescopes over the original gaps.

For any product of at most \(L_*\) factors, expand each into the block diagonal and the strictly lower part. Each nonzero term uses at most \(m-1\) strict factors, each of norm at most \(2m\). The diagonal stretches cost at most \(m\) apiece. Counting the choices of strict positions gives the bound
\[
                         K=(16m^2(L_*+1))^{2m+2}.
\]
Each product has entries in \(8^{-m}\mathbb Z\). Only strict factors introduce denominators. Thus the cost in bits grows polynomially in \(m\) even for the whole future.

\subsection{Protecting the answer}\label{sec:protect}

The guard is a single source with coefficient \(+1\) into \(E_\ell\). Write \(t_*\) for the projected time of its kick from \cref{sec:guard} after the change of time. Give it slope \(-K_0\) and intercept \(K_0t_*\). Choose an integer \(V\) larger by at least one than every absolute initial slope except the guard's. Use the product bound \(K\) of \cref{sec:products}, including the guard, and take \(K_0=20KV\). This choice works for all words since the only variable datum is an intercept. Before the change of time the guard has positive impulse \(K_0/(1+\beta u_*)\) at \(u_*=U_0-1+\Delta/16\), as required in \cref{sec:guard}.

The coordinate vector of the guard is fixed by all updates before it fires. At that hit it becomes minus the sum of itself and the coordinate vector of \(E_\ell\). Both are then unchanged until one of these two labels hits. The guard, a source, never hits again. Thus even if we alter the initial slopes by less than one, the guard contributes at least \(K_0-1\) to the slope of \(E_\ell\) after firing and before any further hit there. All other slopes together contribute at most \(KV\) in absolute value. Hence \(E_\ell\) stays open forever, provided the prescribed hits through the guard survive the perturbation.

\subsection{Separating simultaneous hits}\label{sec:split}

Neither endpoint is a hit. Ties inside the schedule occur only between labels with zero coefficients in both directions. For the new column, the hits at \(P_1,D\) lie strictly on the constant part of the displacement. The time at which the last answer gap would close differs from the guard time by \(\Delta/16\) in schedule time. All kicks arrive at positive receiving gaps. We remove the ties without knowing the answers.

\smallskip\noindent\textit{Effective margins.} Choose a power of two \(D\ge100\) to bound \(K,8^m,m\), all initial coefficients in the new time coordinate, the cut and a common denominator \(q\) of the coefficients and cut. Use a single denominator for all words by including the constant and linear parts of \(b_j\) from \cref{sec:spacing}. This takes polynomially many bits. For any possible prefix product \(M\) the coefficients have size at most \(D^2\) and denominator dividing \(8^mq\le D^2\). Thus each candidate time is a ratio of integers of size at most \(D^4\). Subtraction and substitution show that \(D^{-20}\) bounds from below every nonzero speed, nonzero difference between candidate times or cuts, and nonzero absolute gap at those times. Include comparisons at the actual hits of the desired schedule, in any order within a tied group. These estimates do not require a list of those hits.

\smallskip\noindent\textit{Two perturbations.} Number the labels \(1,\ldots,m\). Add \(D^{-100i}\) to the initial projected slope of label \(i\). This makes every possible entry of \(Mv\) nonzero. In fact, in a nontrivial affine equation with integer coefficients of absolute value below \(R\), substitution of \(R^{-i}\) for the variables cannot give zero. Multiply by \(R^j\) for the last nonzero variable coefficient \(j\) and reduce modulo \(R\). Here we use \(R=D^{100}\), clear denominators and use invertibility of \(M\).

Next add \(E^{-i}\) to each corresponding intercept. Choose \(E\) a power of two larger than \(D^{100}\) and larger than every cleared coefficient of
\[
                      (Mv)_j(Mb)_i-(Mv)_i(Mb)_j=0\qquad(i\ne j)
\]
viewed as an equation in the intercept perturbations. For example take \(E=D^{200m+200}\). The new slope denominator only acquires a factor \(D^{100m}\), and one can clear the products by \((8^mq)^2D^{100m}\). The linear part is nonzero since the two rows of \(M\) are independent. The same modular argument excludes all ties.

Through \(H_*<1\) the two perturbations preserve the schedule, up to the ordering of each tied group. Indeed the changes to the affine coefficients after any prefix are at most \(2D^{-99}\). Incoming zeros in a group move less than \(D^{-70}\). No two members change each other's gaps or slopes, and the other gaps remain positive throughout these windows, using the \(D^{-20}\) margins and speed bound \(D^2\). Each member decreases to its zero and increases afterwards. The group product is independent of its internal order. Interpolation between windows proves the claim by induction.

Beyond the cut the perturbed ideal motion has a unique continuation. No two prospective zeros coincide, no slope vanishes, and the bound \(L_*\) forces a last hit. All slopes are positive thereafter. Repeat the rational bounds with the enlarged denominators. Choose a power of two \(F\ge 1000\) dominating \(100m,K,L_*,\beta\), the norms of the grid positions, all absolute affine coefficients, and all candidate times in absolute value plus two. Also bound by \(F\) the reciprocals of nonzero time differences, speeds and gaps at events and cuts. Use the same \(D,E,F\) and perturbations for all words. Include \(2^n\) in the bounds for \(F\). To avoid any dependence on the drawing still to be made, bound the positions by their grid norms plus one. Its bit length is polynomial. No continuation needs to be computed. In particular \(H_*\) remains strictly between events or beyond the last one.

\subsection{From affine gaps to disk trajectories}\label{sec:disks}

We prescribe the state of the disks at the start of the computation, now denoted by \(t=0\). The preparation will end with a long free flight into this state. A small common rotation in the velocity field keeps unintended pairs apart even on arbitrarily long flights.

Use the drawing of \cref{sec:packing} with
\[
      \step=F^{-60},\quad s_*=\step^m,\quad B=(F/s_*)^{40},
      \qquad \theta=B^{-100},\quad \sigma=B^{-150}.
\]
Here and below \(B\) denotes the large parameter for the launch. Write \(b,v\) for the perturbed projected initial data. Assign vectors \(X,Y\) to vertices with
\[
                    a_e(p)X=s_e b_e,\qquad a_e(p)Y=s_e v_e.
\]
Set \(X,Y\) to zero at a root other than the outer endpoint of \(P_0\) and sum the prescribed increments along each path, multiplying each increment by the unit vector along that step. There is just one path, so this works exactly and rationally. Their stacked Euclidean norms are below \(F^4\).

From now on \(J\) denotes counterclockwise rotation by a right angle, acting on each disk separately. In a frame moving at constant velocity prescribe initial positions and velocities
\[
                         x=p+\sigma X,\qquad h=\theta Jp+\sigma Y.
\]
We allow an error of norm at most \(\sigma s_* F^{-15}\) in each stacked vector. Since \(a_e(p)Jp=0\), the larger transverse term changes no first-order rate.

\begin{lemma}\label{lem:tracking}
With these errors the disks have precisely the perturbed ideal list of hits, in order, with each hit on the prescribed side of \(H_*\). All hits are transverse, binary and at distinct times. The incoming free lines extend back indefinitely without contact.
\end{lemma}

\begin{proof}

For actual positions \(x(t)\) write
\begin{equation}\label{eq:q}
        q_e(t)=\frac{|x_i(t)-x_j(t)|^2-1}{2\sigma s_e},\qquad
        Z=(q-t\dot q,\dot q).
\end{equation}
Energy bounds the stacked speed by \(2F^4\theta\), so up to time \(F\) all disks stay within \(F^7\theta\) of their reference positions and all nonedges remain clear. Expanding the square and its derivative, the initial error in \(Z\) is at most \(5F^{-15}+F^{12}(\theta+\sigma)/s_*<F^{-13}\) in maximum norm.

In free flight \(\ddot q_e=|\dot x_i-\dot x_j|^2/(\sigma s_e)\) and \(\dot Z=(-t\ddot q,\ddot q)\). The total free-flight variation through time \(F\) is at most \(F^{13}\theta^2/(\sigma s_*)\). At a collision of \(e\) the orthogonal projection rule changes the stacked velocity by \(-\sigma s_e\dot q_e\, a_e(x)^\top\). Consequently both components of \(Z\) transform by the same update as \(M_e\) in \cref{sec:products}, now with column entries
\[
                        C^{\rm act}_{fe}=(s_e/s_f)\,a_f(x)\cdot a_e(x).
\]
The time of impact drops out because \(q_e=0\). By \eqref{eq:angles} and the displacement bound the maximum column-entry error is at most \(20\step^2+F^{12}\theta/s_*<F^{-100}\).

While following the correct prefix with error below one, the coefficient norm is below \(2F\). At a hit, view the column discrepancy applied to the incoming vector as an additive error. Every additive error is then acted on by a product of ideal matrices of norm at most \(K\le F\). For every such prefix the total error is bounded by
\[
          F\big(F^{-13}+F^{13}\theta^2/(\sigma s_*)+2F^2 F^{-100}\big)<F^{-11}.
\]
This closes the estimate inductively. It also applies on a free extension up to a proposed next hit.

\smallskip\noindent\textit{Order.} Put disjoint windows of radius \(F^{-5}\) around ideal hits. On the incoming affine extension the intended gap changes sign, with endpoint magnitudes at least \(F^{-6}\). Its derivative is at most \(-1/F\). Every other gap on either applicable extension is at least \(1/(2F)\) in the window. The error in the actual gap is below \((1+F)F^{-11}\). Thus the incoming zero is unique and transverse, and no other pair meets there. The pair separates after reflection by convexity of squared distance. Between windows all ideal gaps are at least \(F^{-6}\) by interpolation. Beginning at the first cut proves the order through the last hit and preserves the side of the deadline on which each hit lies.

\smallskip\noindent\textit{The infinite last flight.} At time \(F\) each tree distance has positive derivative since each ideal rate is at least \(1/F\). On a free continuation it can only increase. The impulse per disk at any earlier contact has magnitude at most \(2F\sigma\), by the bound on \(\dot q\). Hence throughout the motion and this continuation the velocity of disk \(i\) differs from \(\theta Jp_i\) by at most \(F^6\sigma\). For a nonedge with \(P=p_i-p_j\) the corresponding difference in positions has the form
\[
           (I+t\theta J)P+E(t),\qquad |E(t)|\le F^8\sigma(1+t).
\]
The leading map dilates lengths by \(\sqrt{1+t^2\theta^2}\). Dividing the error by this factor gives at most \(2F^8\sigma/\theta<s_*/20\). Thus every nonedge stays clear forever.

\smallskip\noindent\textit{The incoming flight.} At time zero each tree distance is decreasing, since the projected slopes started at most \(-1\) before the tiny perturbations. Convexity excludes any earlier contact along a backward free extension. The same estimate for nonedges holds with \(|t|\) on that extension. We can therefore launch the working disks far apart.

\end{proof}

\section{Launching the computation}\label{sec:break}

Call the disks of the tree the \emph{working disks}. They include the cue ball. The first collision sends the cue ball along its required line and passes most of its momentum to its first partner. This partner starts a sequence of collisions that launches the other working disks, one at a time. In this section we construct the shot for the word zero. We keep all resting centers fixed when we vary the word in \cref{sec:launch}.

\subsection{Ordering the launch}\label{sec:lines}

Write \(N\) for the number of working disks. Use laboratory time \(t\) in this section, with the initial shot at \(-2\). Put \(D_0=F^{10}\) and \(U=D_0/\theta\). The motion of \cref{lem:tracking} will start at laboratory time \(U\). We can rotate the whole computation by a matrix \(\mathcal R\) and add a common velocity. First consider the intercepts
\[
                 \rho_i=\mathcal R(x_i-Uh_i)
                  =-D_0\mathcal R Jp_i+\mathcal R p_i+O(U\sigma F^4)
\]
of the desired working lines at time zero. Here \(x,h\) are the nominal initial data in \cref{sec:disks}. The intercepts have norm less than \(B\) and their mutual distances exceed \(D_0/2\).

Choose a clockwise rotation with tangent of the angle magnitude \(q\in[1/12,1/8]\) so that both coordinates of every intercept difference have magnitude at least \(500\). Test \(100N^2\) equally spaced rational half-angle tangents in \([1/22,1/18]\). Each projection forbids an interval of length \(O(1/D_0)\) around its zero, shorter than the mesh spacing. Thus a choice exists. Order the disks by decreasing \(\rho_{iy}\), and call the region \(|y-\rho_{iy}|\le6\) the strip for disk \(i\).

On the grid the tip of the answer row minimizes \(x+qy\) and the outer vertex of \(P_0\) maximizes it. The nearest competitor at either end loses by at least \(1/12\). The \(O(m^2\step)\) changes of the drawing preserve the strict inequalities. The vertical component of \(-\mathcal R Jp\) is proportional to \(-(x+qy)\), hence the term \(-D_0\mathcal R Jp\) puts the tip first and the variable leaf last in this order. In particular the cue is disk \(1\) and the outside endpoint of \(P_0\) is disk \(N\).

With \(\ey=(0,1)\), prescribe the lines
\begin{equation}\label{eq:lines}
          \rho_i+tV_i,\qquad V_i=\ey+\mathcal R(h_i-h_1).
\end{equation}
All velocities differ from \(\ey\) by less than \(B^{-40}\), and \(V_1=\ey\) exactly. At \(U\) the lines give the desired positions and velocities up to the same translation and change of velocity for every disk.

\subsection{The cue and its first partner}\label{sec:turns}

Put \(R_0=B^2\), \(R=R_0-1/(4R_0)\) and \(T_f=2B^{12}\). Use initial velocity \((-T_f,1)\). At \(s=-2+R/T_f\) the cue reaches \(Q=\rho_1+s\ey\) and hits a resting disk at \(Q+u\), where \(u=(-1,0)\). Thus its starting point \(z_0\) at time \(-2\) is \(Q-(R/T_f)(-T_f,1)\). By \eqref{eq:rule} the cue retains precisely \(\ey\) and will be the tip disk. Its first partner moves left at speed \(T_f\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.83cm,y=.63cm,font=\sffamily\small,>=Stealth]
\draw[sea,very thick,->] (8.9,2.05)--(5.7,2.15);
\draw[sea,very thick,->] (5.7,2.15)--(5.7,4);
\draw[ink,very thick,->] (5.45,2.15)--(1.3,2.15)--(0,.35)--(.16,-1.55);
\draw[rust,thick,->] (1.3,2.15)--(-.5,3.55);
\draw[rust,thick,->] (0,.35)--(-2,.22);
\foreach \x/\y in {5.7/2.15,5.45/2.15,1.3/2.15,0/.35}
 \fill[ink] (\x,\y) circle (2.2pt);
\node[above right,sea] at (6.4,2.25){Incoming cue};
\node[left,sea] at (5.55,3.63){To the detector};
\node[below,ink] at (3.55,2.15){First partner};
\node[above left] at (1.58,2.18){\(A\)};
\node[right] at (.09,.37){\(C\)};
\node[right] at (.3,-1.0){To the other rows};
\end{tikzpicture}
\caption{The first partner turns twice and sends the fast motion down past the other disks. The cue ball has already begun its free flight toward the detector. Directions are exaggerated.}\label{fig:turns}
\end{figure}

As in \cref{fig:turns}, put \(A=(-R+120,Q_y)\), \(a=(-4/5,3/5)\), \(v=Ja=(-3/5,-4/5)\) and \(C=A+200v=(-R,Q_y-160)\). Let \(k\) be the unit vector proportional to \((1/R,-1)\) and \(c=-Jk\). The vector \(k\) is rational by the half-angle formula with parameter \(1/(2R_0)\). Put resting disks at \(A+a\) and \(C+c\). At \(A\) and \(C\) the first partner successively keeps its velocity projections onto \(v\) and \(k\). Its new velocity is \((S/R,-S)\) where
\[
             S=T_f(u\cdot v)(v\cdot k)(-k_y)
                     =(24/25+o(1)) B^{12}.
\]
It reaches \(C\) at \(s+|A-Q-u|/T_f+200/(T_f\,u\cdot v)\), above every remaining strip by at least \(330\). We start the remaining launches here. The cue and its partner have separated by convexity before the first turn. The two displaced disks travel left at horizontal speeds \((16/25)T_f\) and \((9/25+o(1))T_f\). The first also rises at \((12/25)T_f\) and is already over \(90\) farther left at the second turn. The second goes slightly down. It passes left of every remaining path well before the next strip, with slope \(1/R\). Both therefore depart freely. The upper strip stays clear of all other preparation rows.

\subsection{Two collisions to launch a working disk}\label{sec:relay}

In each downward flight we transfer the fast motion head-on to a fresh resting disk, called a \emph{carrier}. This limits how many partners any one disk needs. At the next strip the carrier glances off a resting \emph{relay}. The relay travels to the right, strikes the resting working disk and continues to the right. The following choice of directions gives the required speed and keeps the departing relays apart.

Start at \(C\) with velocity \(M_1=(S/R,-S)\). For \(i=2,\ldots,N\), the carrier with velocity \(M=M_{i-1}\) hits relay \(i\) with normal \(d_i\) from carrier to relay. The relay hits working disk \(i\) with normal \(n_i\). The velocities are
\[
 \begin{aligned}
    u_i&=(M\cdot d_i)d_i,             & M_i&=M-u_i,\\
    v_i&=(u_i\cdot n_i)n_i,           & w_i&=u_i-v_i .
 \end{aligned}
\]
Here \(M_i\) continues down to the next carrier, \(u_i,w_i\) are the relay velocities before and after launching the working disk, and \(v_i\) is the working velocity. We require \(|v_i-V_i|<B^{-300}\).

\smallskip\noindent\textit{Choosing rational normals.} Write \(d(t)=(1-t^2,2t)/(1+t^2)\). Choose \(n_i\) of the form \(Jd(t)\) within \(B^{-310}\) of the direction of \(V_i\), by bisecting \(V_i\cdot d(t)=0\) on \([-1/10,1/10]\). Next choose \(d_i=d(t)\) by bisecting
\[
              (M\cdot d(t))(d(t)\cdot n_i)= V_i\cdot n_i
              \quad\text{on}\quad [1/(3R),1/R]
\]
to residual \(B^{-310}\). Assuming \(M=(S/R+O(BR),-S+O(B))\), the left side at these endpoints is respectively positive of order \(S/R^2\) and negative of that order. Its derivative is \(O(S)\). Polynomially many bisections suffice, with rational tests, and both incident speeds are positive.

\smallskip\noindent\textit{Exit speeds.} We have \(u_i=O(R)\) from \(d_i\cdot n_i\asymp1/R\). The vector \(w_i\) is perpendicular to \(n_i\), so \(w_{iy}=O(B^{-38})\) and \(u_{iy}=1+O(B^{-38})\). Since \(M_i\) is perpendicular to \(u_i\),
\[
       \frac{u_{ix}}{u_{iy}}=\frac{-M_{iy}}{M_{ix}},\qquad
       u_{ix}=R+O(BR^3/S).
\]
These estimates close the induction on \(M\). Subtracting \(u_{i+1}\) from \(M_i\) increases the ratio \(-M_{iy}/M_{ix}\) by \((1+o(1))R^3/S\). The error \(O(B^{-38}R)\) in using this ratio for \(w_{ix}\) is smaller. Therefore \(w_{i+1,x}-w_{ix}>R^3/(4S)\). All asymptotic estimates here are uniform for \(N\le B\).

\subsection{Locating the resting centers}\label{sec:sites}

Let \(s_1,z_1\) be the time and location of the turn at \(C\). Suppose the last carrier has left \(z_{i-1}\) at time \(s_{i-1}\) with velocity \(M_{i-1}\). Write \(k_{i-1}=M_{i-1}/|M_{i-1}|\). A head-on transfer advances the moving center by one diameter in this direction. At time \(s_i\) the next carrier at \(z_i\) hits the relay at \(r_i=z_i+d_i\). At \(t_i\) the relay strikes the working disk at \(\rho_i+t_i v_i\). The two expressions for the first contact point are
\begin{align*}
 z_i&=z_{i-1}+k_{i-1}+(s_i-s_{i-1})M_{i-1}\\
    &=\rho_i-n_i-d_i+s_i v_i+(s_i-t_i)w_i .
\end{align*}
Taking the dot product with \(n_i\) eliminates \(t_i\), since \(w_i\) is perpendicular to \(n_i\). The slope in the equation for \(s_i\) is \((M_{i-1}-v_i)\cdot n_i=-(1+o(1))S\). Solve for \(t_i\) from the horizontal component.

While the fast path descends to height \(-5B\) its horizontal coordinate stays at \(-R+O(B/R)\). This includes the extra advances, each at most \(2/R\) horizontally. At the solution its height is \(\rho_{iy}+s_i-1+O(1/R)\). Thus each flight exists, with drop greater than \(330\) for the first and \(490\) thereafter. We have
\[
 s_i=-2+O(R/S),\qquad s_i-s_{i-1}>300/S,\qquad
 |R(t_i+1)-\rho_{ix}|<5.
\]
The last estimate follows by substitution, using \(R^2/S+BR^3/S=o(1)\). Hence all \(t_i\) are within \(2/B\) of \(-1\) and separated by at least \(400/R\).

Place the resting centers at \(r_i\) and \(\rho_i+t_i v_i\). For the handoff put a resting carrier midway between \(z_{i-1}+k_{i-1}\) and \(z_i\). The handoff occurs halfway through the flight and the incoming carrier stops one diameter behind the new one. The sites lie within ten of the midpoints in height between consecutive turns.

\subsection{Separation and accuracy}\label{sec:separation}

Until time zero the relay and its working disk stay within six in height of \(\rho_{iy}\). The strips are disjoint, and the handoffs are between them. The fast path crosses each strip once, far from the working disk. All prescribed incoming normal speeds are positive. Convexity of squared distance on each free line gives a first contact at the specified time and separation thereafter, up to the next change of line. At a handoff the outgoing disk is already far below the preceding strip. When a relay changes direction at the working disk, the fast path is already far below it. Together with the two turns in \cref{sec:turns}, these estimates also give initial distances greater than \(100\).

At zero the final carrier is below \(-S\) and receding. The relays are within \(5B\) of horizontal coordinate \(R\) and move right faster than \(R/2\). They outrun all working disks, whose speeds are below two by energy conservation in the moving frame. Until time \(B^9\) the relays retain vertical separation greater than \(100\). Thereafter their horizontal separations exceed \(B^9R^3/(4S)-10B>100\). The stopped carriers lie near \(x=-R\). We check their separation also for the other shots in \cref{sec:depart}.

All directions are rational. In particular \(k_{i-1}\) is the downward unit tangent at the preceding contact. The bisections use polynomially many bits independently of earlier denominators. At fixed directions the velocity updates are linear rational maps and the recurrence for \(z_i,s_i\) is affine. The bit lengths of common denominators in their products grow at most additively. The nominal error at time \(U\) in both stacked vectors is at most
\[
                 \sqrt N(1+U)B^{-300}<\sigma s_*F^{-15}.
\]
The incoming part of \cref{lem:tracking} therefore gives a free approach from zero to \(U\).

\section{Programming the shot}\label{sec:launch}

We have built a shot for word zero. For word \(j\) only one intercept in the ideal equations changes, by \(b_j-b_0\) on \(P_0\) in \cref{sec:spacing}. Neither perturbation in \cref{sec:split} depends on the word. Since \(P_0\) ends at a leaf, we can realize this change by shifting the last working disk alone.

Let \(a_0\) be the vertical component of the rotated unit ray from the preceding vertex to the leaf. It exceeds \(1/20\). In the coordinates of \eqref{eq:lines} the required vertical displacement at time \(U\) is
\begin{equation}\label{eq:shift}
               \chi_j=\sigma s_{P_0}(b_j-b_0)/a_0 .
\end{equation}
This changes the required scalar product on just one edge. It gives another valid choice of the last increment in \cref{sec:disks}, with the same norm bound. The ideal velocity is unchanged.

A small change in the cue ball's starting height changes every collision on the fast path. The last relay must be much more sensitive to this change than the earlier ones. To see why this happens, prescribe the direction at the last relay and follow the path backward. Each step backward reduces the required change of direction by a factor \(O(R/S)\).

\begin{lemma}\label{lem:program}
With the resting centers and cue velocity of \cref{sec:break} fixed, there is a nonzero rational \(\delta\), computable in polynomial time, with the following property. Moving the start vertically by \(j\delta\), even with relative error at most \(B^{-40}\), gives the working state for word \(j\) at time \(U\) within the tolerance of \cref{lem:tracking}.
\end{lemma}

\subsection{Following the fast path backward}\label{sec:inverse}

We parametrize unit directions by angle, writing \(d(\alpha)=(\cos\alpha,\sin\alpha)\) and \(k(\alpha)=-Jd(\alpha)\). Number the turns starting at \(C\) by \(1,\ldots,N\). At turn \(i\) the fast disk leaves along \(k(\alpha_i)\). The normal at an ordinary relay is \(d(\alpha_i)\). At \(C\) it is \(-d(\alpha_1)\). Denote these signs by \(e_i\) and the fixed resting targets by \(r_i\). At the handoff to the next carrier, whose fixed center is \(c_i\), the normal is \(k(\psi_i)\). Nominally \(\psi_i=\alpha_i\). At an ordinary relay, \(i\ge2\), the projected incoming speed is
\[
             a_i=|M_{i-1}|\sin(\psi_{i-1}-\alpha_i).
\]
Here \(M_{i-1}\) is its incident velocity. For the nominal shot \(a_i=R(1+O(B^{-4}))\) and \(|M_{i-1}|=S(1+O(B^{-4}))\).

\smallskip\noindent\textit{Inverse construction.} Fix all resting positions. Let \(\tau\) be the change of \(\alpha_N\). Knowing \(\alpha_{i+1}\) determines \(z_{i+1}=r_{i+1}-d(\alpha_{i+1})\). The flight to this point starts at the fixed center \(c_i\) of the new carrier. At that instant the previous carrier is one diameter behind. Thus
\[
 \begin{aligned}
 z_{i+1}&=c_i+l'_i k(\psi_i),\\
 c_i-k(\psi_i)&=r_i-e_i d(\alpha_i)+l_i k(\alpha_i).
 \end{aligned}
\]
Here \(r_1=C+c\) is the first fixed target in this numbering. Both nominal lengths exceed \(100\). Differentiating the first equation and the scalar relation \(d(\alpha_i)\cdot(r_i-c_i+k(\psi_i))=e_i\) gives
\[
 \frac{d\psi_i}{d\alpha_{i+1}}=-\frac{\sin(\psi_i-\alpha_{i+1})}{l'_i},
 \qquad
 \frac{d\alpha_i}{d\psi_i}=-\frac{\cos(\psi_i-\alpha_i)}{l_i}.
\]
These formulas hold for \(|\tau|\le B^{-60}\). The first equation determines the new direction by normalizing \(z_{i+1}-c_i\). In the second equation \(l_i\) is the positive square root of \(|c_i-k(\psi_i)-r_i|^2-1\). When just the next angle moves by at most \(B^{-60}\) both lengths change by \(O(B^{-60})\) and stay above \(40\). Both earlier angles change by less than \(B^{-60}\). Consequently the derivatives contract by \(O(R/S)\) per relay since each sine in the numerator starts between \(R/(2S)\) and \(2R/S\).

Continue back through \(A\) and the first hit. Let \(\gamma,\lambda\) denote the angles of the normals \(a,u\) in \cref{sec:turns}, now variable. The flight from \(A\) to \(C\) has direction \(Ja\), that from the fixed first partner site to \(A\) has direction \(u\). Let the corresponding lengths be \(l_A,l_0\). Differentiating the two endpoint equations and projecting perpendicular to each flight gives
\[
       \frac{d\gamma}{d\alpha_1}=\frac{a\cdot k(\alpha_1)}{l_A},
       \qquad
       \frac{d\lambda}{d\gamma}=-\frac{u\cdot a}{l_0}.
\]
Indeed \(Jc=k(\alpha_1)\) and the contact points at \(C,A\) are the fixed target sites minus \(c,a\). Nominally \(l_A=200\) and \(l_0\sim R\). Both numerators are bounded away from zero. The same local inverse argument applies, taking positive lengths and the indicated continuous branches.

Let \(x_0\) be the starting abscissa. If the first impact point is \(z\), the required starting height is \(\xi=z_y+(z_x-x_0)/T_f\). Since the first target is fixed and \(u=(-1,0)\) at the base, \(d\xi/d\lambda=1\) there. Thus at zero
\[
 H_0=\xi'(0)=\frac{-u\cdot a}{l_0}\,\frac{a\cdot k(\alpha_1)}{l_A}
        \prod_{i=1}^{N-1}
       \frac{\sin(\psi_i-\alpha_{i+1})\cos(\psi_i-\alpha_i)}
            {l'_i l_i}\ne0 .
\]
All nominal unit directions are rational. Lengths are dot products with known directions. At the base point all sines and cosines of differences are determinants and dot products of these directions. Hence \(H_0\) is rational with polynomial bit length. Each length is bounded below by a constant and changes by \(O(|\tau|)\). Each numerator changes by \(O(|\tau|)\), and the smallest sine is at least \(R/(3S)\) throughout. Thus each factor, including \(d\xi/d\lambda\), changes relatively by \(O(B^{10}|\tau|)\). There are \(O(B)\) factors, so \(\xi'(\tau)=H_0(1+O(B^{-40}))\) on \(|\tau|\le B^{-60}\).

\subsection{How far the last disk moves}\label{sec:accuracy}

Differentiate locally in \(\alpha_i\) for \(i\ge2\), incorporating the preceding changes determined by the inverse construction. The incoming speed is the initial speed times the projection factors at earlier turns and handoffs. These are cosines of angle differences, bounded away from zero. All but the two bends and the initial hit use angles \(O(R/S)\). The sum of the absolute derivatives of all earlier directions is \(O(R/S)\) by contraction. The incident speed therefore has derivative \(O(R)\). In differentiating \(a_i\), the term from the local angle is \(-|M_{i-1}|\cos(\psi_{i-1}-\alpha_i)\), and the two terms from the incoming motion cost \(O(R)\). Thus
\[
              a_i=R(1+O(B^{-4})),\qquad
              \frac{da_i}{d\alpha_i}=-S(1+O(B^{-4})).
\]
At the first hit the cue retains its projection tangent to the first target. Its velocity derivative in \(\lambda\) is \(O(T_f)\). With respect to \(\tau\) it is \(O(1)\) since there are at least two contractions by \(O(R/S)\) before reaching that angle.

For a relay flight to a working disk \(i\ge2\) write the fixed displacement to the resting center as \(l d(\alpha_i)+n_i\), with \(l=O(R)\) and \(n_i\) the contact normal. At the base \(\pi_i=d(\alpha_i)\cdot n_i=R^{-1}(1+O(B^{-4}))\). Differentiating with respect to \(\alpha_i\) using \(n_i\cdot n_i'=0\) gives \(|l'|\le l/\pi_i\) and \(|n_i'|=O(R^2)\). These bounds persist over \(B^{-60}\) since \(\pi_i\) varies by \(O(R^2 B^{-60})\). The working velocity is \(v_i=a_i \pi_i n_i\). Hence
\[
              \frac{dv_N}{d\tau}=-(S/R)\ey+O(B^9),\qquad
              \left|\frac{dv_i}{d\tau}\right|=O(1)\quad(i<N).
\]
For the last relay \(n_N\) is within \(O(B^{-40})\) of \(\ey\) on this interval. The relative \(O(B^{-4})\) error in the leading term costs \(O(B^6)\). Differentiation of \(\pi_i n_i\) costs \(O(R^3)\) after multiplication by \(a_i\). At earlier relays the leading \(S/R\) factor is canceled by backward contraction.

The launch times and the intercepts of the working lines have derivatives in \(\tau\) bounded by \(B^{20}\). To see this, differentiate the distances, speed products and flight times. Each segment length and its derivative are \(O(R^2)\) or smaller. All speeds before transfer exceed one, with derivatives \(O(T_f)\). There are at most \(3B\) terms. Working centers at contact are fixed except for the cue, whose first contact changes with derivative at most two. The times change by at most \(B^{-40}\), much less than their separations in \cref{sec:sites}. The incident speeds stay positive and all the position changes up to time zero are \(O(B^{20}B^{-60})\), so the strip exclusions persist. This includes the two departing disks of \cref{sec:turns}.

\begin{proof}[Proof of \cref{lem:program}] Since \(\chi_j=j\chi_1\), prescribe a vertical shift
\[
                              j\delta=-H_0\,\frac{\chi_j R}{US}.
\]
All the factors for \(j=1\) are nonzero rationals computable in polynomial time. Allow a relative error of at most \(B^{-40}\). The mean value theorem and the uniform derivative estimate give a unique nearby angle with \(\tau=-\chi_j R(1+O(B^{-40}))/(US)\). This lies well inside the interval by \(|\chi_j|\le40\sigma F\).

Integrating the velocity estimate to time \(U\), the last vertical displacement differs from \(\chi_j\) by \(O(|\chi_j|/B)\). The unwanted horizontal change obeys the same bound. Each earlier change is \(O(|\chi_j|B^{-10})\). Intercept errors cost at most \(B^{20}|\tau|\) per disk. With the nominal launch error the total in both stacked vectors is at most
\[
           O\big(\sqrt{N}(\sigma F/B+(1+U)B^{-300})\big)
                     <\sigma s_*F^{-15}.
\]
This is the tolerance in \cref{lem:tracking}, including the backward extension to the launch.
\end{proof}

\subsection{Excluding later collisions}\label{sec:depart}

The relays retain their exit estimates, with at least half the horizontal speed spacing. At a handoff the old carrier has a residual velocity parallel to \(d(\psi_i)\) of magnitude comparable with \(S|\psi_i-\alpha_i|\). The mismatches vanish on the nominal shot. Otherwise each is comparable to the change of \(\psi_i\) since \(\alpha_i\) varies oppositely with derivative of magnitude below \(1/40\). The derivative of each mismatch has constant sign by the inverse formulas. The earlier of two successive residual speeds is smaller by a factor \(O(R/S)\) by the derivative formulas and monotonicity. Thus relative velocity between two old carriers is either zero or has absolute slope at most \(4/R\). Their positions at time zero have horizontal differences below one and vertical differences above \(100\). Their future lines stay clear, since horizontal separation at most one allows a vertical change below \(8/R\).

All these residual speeds are \(O(S B^{-60})\). The old carriers start near \(x=-R\). Until time \(10B\) they stay far left of the working disks. By then all working disks are above them and moving upward at speed greater than \(0.9\). The relays recede to the right, and the final carrier recedes below the array. The two earlier ejections of \cref{sec:turns} are already far to the left and faster leftward than every other disk. This proves the auxiliary exclusions for all time.

\subsection{Unit spacing of the starting points}\label{sec:unit}

The incoming lines are very close together. By placing the starting points along a line nearly parallel to the velocity we can put consecutive starts one diameter apart, as in \cref{fig:starts}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.2cm,y=.86cm,font=\sffamily\small]
\draw[muted,dashed] (-.6,0)--(6.8,0);
\draw[ink,thick] (0,0)--(2.7,2.7);
\foreach \t in {0,1,2,3}{
\draw[sea,very thick,-{Stealth}] (.9*\t,.9*\t)--(.24*\t-.88,-1.2);
\fill[ink] (.9*\t,.9*\t) circle (2.55pt);
\fill[sea] (.24*\t,0) circle (1.75pt);
}
\node[above left] at (.88,.94){\(\omega\)};
\node[left] at (-.04,.21){\(z_0\)};
\node[right] at (2.85,2.65){Possible starting points};
\node[right] at (2.85,.36){Line \(x=x_0\)};
\node[right] at (2.85,-.65){Parallel incoming flights};
\end{tikzpicture}
\caption{The possible shots share a velocity. The starting points are much farther apart than the points where the incoming lines cross \(x=x_0\). Only one cue ball is present. The drawing is rotated and the angle exaggerated.}\label{fig:starts}
\end{figure}

Choose a rational unit vector \(\omega\) with \(\omega_x>0\) such that
\[
              \left|\omega_y+\omega_x/T_f-\delta\right|\le B^{-40}|\delta|.
\]
Indeed take \(\omega=(1-t^2,-2t)/(1+t^2)\) and bisect over \(0\le t\le1/T_f\). The projection \(\omega_y+\omega_x/T_f\) decreases from \(1/T_f\) to \(-1/T_f\) with bounded derivative. Since \(0<|\delta|\ll1/T_f\) and its bit length is polynomial, polynomially many bisections suffice.

With \(z_0\) the nominal start in \cref{sec:turns}, start at \(z_0+j\omega\) with velocity \((-T_f,1)\). Until reaching abscissa \(x_0\) the cue is more than \(100\) to the right of every resting disk. It crosses that line at vertical offset \(j(\omega_y+\omega_x/T_f)\) from \(z_0\), within the tolerance of \cref{lem:program}. All other disks are still at rest, so the only further effect is a delay of \(j\omega_x/T_f\le F/T_f\). Every physical hit near the deadline is more than \(1/(2F)\) from it before speed scaling, by the cut margin \(1/F\) and the windows in \cref{lem:tracking}. So the additional flight changes no count. Multiply the velocity by \(W_*=2+U+H_*\). Translate \(z_0\) to zero and apply the rational rotation with rows \((\omega_x,\omega_y)\) and \((-\omega_y,\omega_x)\). The new starting positions are \((j,0)\).

\begin{proof}[Proof of \cref{thm:break}]
The construction uses polynomially many disks and rational operations on numbers of polynomial bit length. Every resting center, the initial velocity and the detector are independent of \(j\). The cue always hits the first partner of \cref{sec:turns}. During the working motion its only possible neighbor in the tree is the detector. By \cref{sec:guard,sec:protect} their gap closes once on acceptance and never on rejection. By \cref{lem:tracking,sec:depart} this holds for the entire motion. The time margin in \cref{sec:unit} puts the collision on acceptance strictly before time one.
\end{proof}

The first partner meets the cue, two turn disks and the first carrier. Each later carrier meets at most three partners, each relay two, and each ordinary working disk its relay plus at most three tree neighbors. Thus each disk meets at most four partners. The break uses \(1+2+3(N-1)=3N\) preparatory hits. The \(3N+1\) disks start at mutual distances exceeding \(100\). All impacts are binary, transverse and at distinct times.

Appendix~\ref{sec:program} gives two variants. We can keep the cue ball fixed and vary the position of one resting disk. We can also recover the answer from the parity of the total collision count.

\partbreak

\section{An infinite supply of memory}\label{sec:tape}

Call the cue ball the \emph{traveller}. It writes a bit by knocking a resting ball out of its path and reads the bit by returning to that site. Only the order of the visits matters for the computation. The proof of \cref{thm:array} is independent of the finite construction.

\subsection{Turning and storing a bit}\label{sec:turn}
Let the traveller have velocity \(su\), with \(s>0\) and \(|u|=1\).
For a unit direction \(v\) with \(0<c=u\cdot v<1\), put
\[
     \nu=\frac{u-cv}{\sqrt{1-c^2}} .
\]
To turn at \(P\), place a resting center at \(P+\nu\). By \eqref{eq:rule}, the two velocities after contact are
\begin{equation}\label{eq:turn}
         scv,\qquad s\sqrt{1-c^2}\,\nu .
\end{equation}
All incoming speeds give the same outgoing ray for the traveller.

Use one resting ball as a marker, as in \cref{fig:read}. Its presence represents zero. Its absence represents one. A record is written at most once and read at most once.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item To write zero, bypass the marker. To write one, hit it and continue along a prescribed path. Different possible writers can arrive from different directions and have their own continuations.
\item For a read, aim at the marker along a fixed line. If it is present the traveller turns at the marker. Otherwise it goes straight on to a backup ball. Choose a different outgoing direction there. These are the two branches of the read.
\end{itemize}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,thick]
\foreach \x/\on/\txt in {0/1/present,5.65/0/absent}{
 \begin{scope}[shift={(\x,0)}]
  \draw[muted!45,dashed] (.1,0)--(4.5,0);
  \draw[fill=muted!13,muted] (3.86,.14) circle (.13);
  \ifnum\on=1
   \filldraw[fill=sea!20,sea] (1.73,-.13) circle (.13);
   \draw[ink,->] (.1,0)--(1.57,0)--(2.25,1.45);
   \draw[rust,->] (1.89,-.21)--(3,-.73);
   \node[sea,font=\small,anchor=west] at (2.3,1.31){zero};
  \else
   \draw[muted,dashed] (1.73,-.13) circle (.13);
   \draw[ink,->] (.1,0)--(3.68,0)--(4.34,-1.35);
   \draw[rust,->] (4,.21)--(4.92,.64);
   \node[sea,font=\small,anchor=east] at (4,-1.16){one};
  \fi
  \node[ink,font=\small] at (1.05,.72){\txt};
 \end{scope}
}
\end{tikzpicture}
\caption{Reading a bit. A present marker turns the traveller immediately. An absent marker exposes a second target on the same flight. The short arrows follow the ejected balls.}
\label{fig:read}
\end{figure}

Alternative writers share a resting center. Their contact points may differ because their normals can differ.
Conversely, to \emph{join} alternative paths, prescribe one contact point, one normal \(\nu\), one tangent direction \(v\), and distinct approaches
\begin{equation}\label{eq:join}
       u_i=c_i v+\sqrt{1-c_i^2}\,\nu,\qquad 0<c_i<1 .
\end{equation}
All continue along \(v\). We call a marker with its backup, a join, or an ordinary turn a \emph{site}.
The intervening paths will consist of private turns.

\subsection{A new row of tape at each step}\label{sec:scan}
Fix a universal one-tape Turing machine, with a tape infinite in both directions. A cell symbol records the letter and, at the head, the state. A new symbol is a function $f$ of the old symbol and its two neighbors. The old head writes its letter, and an adjacent cell acquires the new head when the transition moves it there. Make the halting state absorbing. A separate bit marks the fixed column $x=0$ and is copied from the middle argument.

For padded input width $w\ge2$, row $k$ records cells from $-k$ through $w-1+k$. Outside the row all symbols are blank. A scan reads from left to right for even $k$ and from right to left for odd $k$. Store an extra bit in the last cell in scan order to terminate the scan. The first scan starts at column zero of row zero. \Cref{fig:scan} illustrates the first three rows.

In a rightward scan, when reading cell $x$ the traveller remembers the preceding two symbols. It can therefore write $f$ for cell $x-1$ in row $k+1$. At the start, initialize the preceding two symbols to blanks. The first output cell is the last one to be read on the next scan, so it receives the end bit. At the last cell $r$ of this scan, use two more blank inputs to write cells $r$ and $r+1$. Begin the next scan at $r+1$. The leftward rule reverses the roles of left and right, respecting the order of arguments of $f$.

Only a bounded number of symbols, flags and operations per cell are needed. Set a flag the first time a scan reads a halting head. Keep the flag through changes of row. After reading column zero of each even row, visit a special site for that row. If the flag is set, enter the return path described in \cref{sec:detector2,sec:detector3}. Otherwise knock out the ball at that site and continue. Every infinite scan sequence visits those sites in consecutive even rows.

Induction on scans proves that, before its first cell is read, the new row holds exactly the next configuration. The head moves by at most one cell, so the two extra blanks suffice. No information about a future machine state is put in the initial array.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.87cm,y=.90cm,font=\footnotesize,>=Stealth]
\foreach \k in {0,1,2}{
 \pgfmathtruncatemacro{\f}{-\k}
 \pgfmathtruncatemacro{\last}{4+\k}
 \foreach \j in {\f,...,\last}{
   \draw[ink!65,fill=white] (\j-.42,-1.27*\k-.28) rectangle (\j+.42,-1.27*\k+.28);}
 \node[anchor=east] at (-3,-1.27*\k){row $\k$};
 \fill[sea] (0,-1.27*\k) circle (2.3pt);}
\draw[thick,->,ink](4.67,0)--(6.27,0);
\draw[thick,->,ink](7.27,-1.27)--(5.67,-1.27);
\draw[thick,->,ink](6.67,-2.54)--(8.27,-2.54);
\foreach \i in {1,2,3}{
 \node at (\i,0){$a_\i$};
 \draw[->,rust] (\i,-.30)--(2,-.95);}
\node at (2,-1.27) {$a'_2$};
\node[anchor=west,align=left] at (6.37,0) {scan};
\end{tikzpicture}
\caption{The logical tape, shown for input width five. A dot marks column zero. After reading \(a_3\), the traveller can write \(a'_2=f(a_1,a_2,a_3)\). The two added cells in each new row allow the head to move one place in either direction.}
\label{fig:scan}
\end{figure}

\subsection{Implementing the finite control}\label{sec:control}
Use one copy of a finite collection of sites per cell of the space--time grid, with two row types. A cell is visited for reading only once. Its record is written by exactly one transition in the preceding scan, except for row zero. A finite transition can be expanded as follows.
\begin{enumerate}
\item For each possible incoming control state, build a finite decision tree reading a binary encoding of the record. Use a separate marker for each internal node, holding the bit it tests. Only one path is read. Thus no marker needs to be read twice.
\item Each leaf determines a finite sequence of writes to records in the next row. To store a record, visit every copy of a bit that should be one. Bypass all copies of zeros. Provide separate approach and departure paths for every alternative writing that bit. No previous write has visited a target record.
\item Where control states agree, join the alternative paths on entering the next decision tree. The special site in column zero has separate nonhalting approaches for the possible continuations. Join halting alternatives before their common final approach.
\end{enumerate}
Each connection between sites, called a \emph{wire}, has a displacement in a fixed finite list of cell offsets, even at a reversal. Insert a private site on each wire, splitting it in two. Now the endpoints of either part can move independently, even when the original wire connected two ports of one site.

The alternatives at a join are mutually exclusive. Each record is written and read once, so the only intentional passage through an absent site is a read of one. The origin bit restricts visits to the reporting site to column zero, even when that site is repeated in every column.

We could initialize a word of width \(w\) by deleting \(O(w)\) markers in row zero. We next eliminate all input-dependent changes to the array.

\subsection{Encoding the input in the starting position}\label{sec:address}
For input \(n\ge1\) we use column \(j=n+1\), so the binary expansion of \(j\) has at least two digits. The machine starts with the word \(1^{j+1}\). It counts the ones, subtracts one, writes \(j\) in binary and discards its leading one. The remaining bits encode a program and data for a universal machine. It simulates that program. Halting for this fixed machine is undecidable by the halting theorem \cite[Theorem 5.1]{Sipser}. Conversely, prefix the desired nonempty binary description by a one to obtain \(j\), then set \(n=j-1\). The starting position is computable in polynomial time and its bit length is linear in the description length.

This initialization may take exponentially many steps. Neither \cref{thm:array} nor \cref{thm:periodic} imposes a deadline.

Start at a private entrance for column \(j\) of row zero.
The traveller first visits columns \(j,j-1,\ldots,0\), then reads the completed row from left to right. During the first pass it does the following.
\begin{enumerate}
\item In the entry column, write a record containing the symbol one, the flag for the last cell in rightward scan order, and no head.
\item On each subsequent positive column write a one with neither end flag nor head. At each column join the possible continuations from the entrance and from the next higher column before going left.
\item At zero write the initial head, letter one and origin bit. Then enter the initial control state of the ordinary rightward scan.
\end{enumerate}
Each write sets every required copy of a bit. The initial pass uses fresh paths, with finitely many new operations per cell. The planar geometry can distinguish the origin directly. For the periodic version install one extra marker per cell and remove only the marker at the origin in the layer being used. During the initial pass the traveller tests this marker to recognize column zero.
The detector and this single missing marker are the only changes to periodicity.

It remains to realize these paths and to show that every displaced ball stays out of the computation.
In both infinite arrays we follow the balls from one collision time to the next. We allow simultaneous collisions of disjoint pairs and verify that only finitely many collisions occur in any bounded time interval.

\section{An array in the plane}\label{sec:plane}
A disk struck by the traveller must never collide again. Speed will keep it away from moving disks. To avoid resting disks we reserve entire lines, including the path of every possible ejection.

\subsection{Separation by speed}
At every turn before the detector require \(1/4<c=u\cdot v<1/2\) in \eqref{eq:turn}.
The ejected disk then moves faster than the traveller.
In the plane \(\nu\) is a signed quarter turn of \(v\), so rational unit headings give rational normals.

\begin{lemma}\label{escape2}
Suppose the proposed motion uses only such turns up to a possible final hit on the detector. Each flight between hits has length greater than $100$. If the prescribed paths miss all unintended resting disks, then all moving disks remain clear of one another except at their prescribed contacts.
\end{lemma}

\begin{proof}
Consider a disk struck at $p+\nu$ when the traveller has center $p$ and incoming speed $s$. At age $t>0$ its distance from $p$ is $1+\sqrt{1-c^2}\,s t$. The traveller stays within $cst$ of $p$. Any disk struck later, after it starts moving, is within $1+cst$ of $p$. Indeed at its launch it is one unit from the traveller, and its speed then is at most $cs$. These inequalities also hold after the final collision, since neither outgoing speed exceeds the incident speed.

The earlier disk therefore stays more than one unit from the traveller. Its distance from the later disk is at least $(\sqrt{1-c^2}-c)st$. By the first later launch, $cst>100$, so this distance exceeds one. The two disks of a final collision separate by the elastic rule. This proves the claim by comparing every earlier launch to every later one.
\end{proof}

\subsection{Reserving clear lines}\label{sec:reserve}
At each possible contact with center \(q\) and normal \(\nu\), reserve the two flight lines through \(q-\nu\) in directions \(u,v\) and the escape line through \(q\) in direction \(\nu\). Keep every unrelated resting center more than \(100\) from all three. The ends of a flight, a marker and its backup on the reading line, and the return path below have their prescribed incidences.

Outside those coincidences and the fixed directions below, choose flight headings distinct modulo quarter turns. This excludes parallelism with earlier flight and escape lines. For a read choose the approach first, then the departures. For a join choose the common departure first, then the approaches in \eqref{eq:join}. Each choice has an open arc available and only finitely many forbidden directions. Rational points of the unit circle suffice.

\subsection{A fixed detector and fixed entrances}\label{sec:detector2}
The traveller starts on a vertical line selected by its input. To report a halt it returns along a fixed parallel line. \Cref{fig:return} shows the two turns that make this possible.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.94cm,y=.92cm,>=Latex,font=\footnotesize,line cap=round]
\begin{scope}
 \draw[muted!65,densely dashed] (0,-.16)--(0,3.57);
 \draw[very thick,ink,-{Stealth}] (-2.05,3.65)--(0,2.8)--(0,.06);
 \draw[fill=sea!18,thick,sea] (.3,2.8) circle (.15);
 \draw[thick,->,rust] (.48,2.8)--(1.66,2.8);
 \foreach \y in {.95,1.8}{\draw[muted,dashed] (.3,\y) circle (.15);}
 \draw[muted] (.51,1.8)--(.69,1.8)--(.69,.95)--(.51,.95);
 \node[anchor=west,align=left] at (.79,1.38){cleared\\sites};
 \draw[thick,fill=rust!20,rust] (.18,-.24) circle (.15);
 \node[anchor=west] at (.42,-.24){detector};
 \node[anchor=east] at (-.14,1.31){return};
 \node[anchor=west] at (-1.98,2.47){halt};
 \fill[ink] (0,2.8) circle (1.65pt);
 \node[anchor=north] at (.13,-.70){Column zero};
\end{scope}
\begin{scope}[shift={(6.18,0)}]
 \draw[ink,very thick,->] (0,3.33)--(0,1.57)--(2.5,.528);
 \draw[fill=white,thick,ink] (0,3.45) circle (.15);
 \draw[fill=sea!18,thick,sea] (-.1154,1.2931) circle (.15);
 \fill[ink] (0,1.57) circle (1.65pt);
 \draw[thick,->,rust] (-.189,1.117)--(-.67,-.04);
 \node[anchor=west] at (.26,3.45) {start};
 \node[anchor=east] at (-.19,1.93){$P_j$};
 \node[anchor=west] at (1.13,1.52){to cell $j$};
 \node[anchor=east] at (-.74,.08){escape};
 \node[anchor=north] at (.35,-.70){Column $j$};
\end{scope}
\end{tikzpicture}
\caption{Two reserved paths in the plane. A halt sends the traveller down the line of sites cleared on previous scans. At an entrance, the same vertical velocity starts the computation for any \(j\). The drawing shortens the free flights.}
\label{fig:return}
\end{figure}

Let $h=(0,-1)$, $e=(1,0)$. Reserve the vertical axis for the return. Put the detector at $m=(3/5,-4/5)$. A traveller arriving along the axis in direction $h$ hits it with the traveller at the origin. Reserve the departing lines through $m$ and the origin in directions $m$ and $h-(h\cdot m)m$ respectively. Both are nonvertical. The disks separate immediately after impact.

Place the successive reporting centers at
\[
                e+Y_j(0,1),\qquad Y_0>1000,\quad Y_{j+1}>Y_j+1000 .
\]
A flag-set approach has normal $e$, outgoing heading $h$ and incoming heading $ch+\sqrt{1-c^2}\,e$. Its escape line is horizontal. Choose a new admissible $c$ for each approach. The ordinary contacts at that same center have unrestricted headings subject to the earlier rules. Apart from the fixed entrances below, keep all remaining lines nonvertical and nonhorizontal. All centers outside these sites and the detector stay at distance greater than $100$ from the return axis.

On reporting a halt, the traveller leaves the reporting turn on the axis toward the origin. Each earlier reporting site has been emptied, and the later ones lie behind it. \Cref{escape2} excludes every departing disk. The detector is reached after a finite free flight. Without a report the detector is protected by the line constraints.

For the input in \cref{sec:address} choose a sufficiently large integer \(A\), fixed once for the machine. Set \(u=(0,-1)\) and
\[
           v=(12/13,-5/13),\qquad \nu=(-5/13,-12/13).
\]
For each integer $j\ge2$ set $P_j=(Aj,0)$ and put a resting center at $P_j+\nu$. The traveller starting $500$ units above $P_j$ strikes it with normal $\nu$, leaves in direction $v$ with speed $5/13$, and sends the resting disk along $\nu$ with speed $12/13$. Connect the departing traveller to the entry for column $j$.

Reserve the lines through each $P_j$ in the three directions $u,v,\nu$. Distinct entrance centers have distance greater than $100$ from the other entrances' reserved lines, since each direction has vertical component of magnitude at least $5/13$. The detector and its two outgoing lines also clear the entrances, by the same calculation at the origin. The return axis is parallel to the first family and far from it.
All possible entrance disks are installed at once. Only the traveller's starting point changes with \(j\).
We first describe the construction against finitely many old lines and centers. In \cref{sec:mesh} we show how to respect all entrances simultaneously.

\subsection{Placing a site}\label{sec:site}
List the cell instructions by increasing $|x|+k$. Add the reporting sites in their scan order. Use \(j\) locally as a placement index, distinct from the input address. For each ordinary connection, wait until its two endpoint sites are placed, then add the private turns of that connection. This gives an input-independent enumeration of finite operations. The cell types have bounded degree, so a cell in the first $r$ diagonals and its connections appear within $O((1+r)^2)$ operations.

At operation $j$ require each new center to have norm greater than $j+1000$. New centers must be farther than $200$ from all previous centers and one another. This ensures local finiteness and long flights. We also preserve every reservation already made. The detector and entrances are already present. The requirement on the norm applies to the new centers, and the protected lines apply to all of them.

Let $q$ be a marker center, $u$ the reading direction and $\nu,\nu'$ the normals for the present and absent branches. Place the backup center at
\[
                            q-\nu+t u+\nu'.
\]
Its contact is exactly $t$ beyond the first one. Taking $t$ large makes both centers clear of every line of the other except the common reading line, since all other headings and escape lines are nonparallel to $u$. On a present read the backup is beyond the turn. On an absent read the marker has gone. The outgoing path from either turn avoids the other center.

With all directions fixed, translate a whole new site along a vector parallel to none of its lines or the previous lines. Each old center then clears every new line and each new center clears every old line. Center separation and the lower bound on norm follow in the same way. For reporting sites use vertical translation. The coincident return axis is governed by \cref{sec:detector2}, and every other relevant line is nonvertical. Choose $Y_j$ successively increasing as required.

This argument reserves both ends of a connection before its internal turns are placed. In particular the first leg can leave its starting site and the last one can arrive from far away, without any existing disk blocking either leg. The remaining problem is to join the two lines with the required turns.

\subsection{A wire with prescribed ends}\label{sec:polygon}
Suppose a wire must leave \(P\) in direction \(d_1\) and reach \(Q\) in direction \(d_m\). The two lines have already been reserved. First make a polygon with those end headings that returns to its start. Scaling it takes the bends far from every obstacle. Then changing just two lengths gives the required endpoint displacement, as in \cref{fig:open}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.6cm,y=1.6cm,font=\footnotesize,>=Stealth]
\pgfmathsetmacro{\len}{(cos(15)+cos(81))/cos(33)}
\foreach \r in {0,1}{
\begin{scope}[xshift=\r*5.8cm]
\coordinate (a) at (0,0);
\coordinate (b) at ($(a)+(15:1)$);
\coordinate (c) at ($(b)+(81:{1+.32*\r})$);
\coordinate (d) at ($(c)+(147:\len)$);
\coordinate (e) at ($(d)+(213:{\len-.60*\r})$);
\coordinate (f) at ($(e)+(279:1)$);
\coordinate (g) at ($(f)+(345:1)$);
\draw[very thick,ink] (a)--(b)--(c)--(d)--(e)--(f)--(g);
\draw[thick,ink,->] (a)--node[below right=-1pt] {\(d_1\)} ($(a)!.69!(b)$);
\draw[thick,ink,->] (f)--node[below left=-1pt] {\(d_6\)} ($(f)!.54!(g)$);
\ifnum\r=1
 \draw[very thick,rust] (b)--node[right]{longer} (c) (d)--node[above left]{shorter} (e);
 \draw[sea,densely dashed,->] (a)--(g);
 \fill[sea] (a) circle (1.5pt) node[below]{\(P\)} (g) circle (1.5pt) node[above right]{\(Q\)};
\else
 \fill[sea] (a) circle (1.5pt) node[below]{\(0\)};
\fi
\end{scope}}
\end{tikzpicture}
\caption{Opening a six-leg polygon. Each successive turn is \(66^\circ\) in this illustration. The dashed vector is the sum of the two length corrections, with signs. The first and last headings stay fixed.}
\label{fig:open}
\end{figure}

\paragraph{Headings}
Five to nine turns suffice. The intervals \([61k,74k]\), \(k=5,\ldots,9\), overlap and cover \([305,666]\), more than a full revolution in degrees. Thus \(k\) equal turns of some angle in \([61^\circ,74^\circ]\) attain the prescribed last heading. Put \(m=k+1\). Perturb the interior directions slightly to rational unit vectors with the required exclusions. All consecutive dot products remain in \((1/4,1/2)\). The extra site in \cref{sec:control} ensures that even a wire leaving a fixed entrance has distinct end headings modulo quarter turns.

\paragraph{Lengths}
The directions \(d_1,d_3,d_5\) already surround zero. Their cyclic angular gaps before perturbation lie between \(64^\circ\) and \(148^\circ\). The identity
\[
    \det(d_3,d_5)d_1+\det(d_5,d_1)d_3+\det(d_1,d_3)d_5=0
\]
gives three closing lengths greater than \(1/2\). Give all other legs small positive lengths and adjust the first two of these three to restore closure. Write \(X_i=\sum_{a\le i}\ell_a d_a\), with \(X_0=X_m=0\).

Keep the directions fixed. For each pair of nonneighboring cyclic vertices require their difference to be parallel to none of the old or new lines, including the entrance families. Both arcs between the vertices contain two independent directions. Hence the sum on one arc can change by any small vector and the other by its negative. Each forbidden equality cuts out a proper hyperplane of closing lengths. Avoid this finite list by a small rational perturbation. Neighboring vertices already differ in the direction of their common leg.

\paragraph{Opening the polygon}
Use lengths \(T\ell_i\), adding constants \(a,b\) to two independent interior lengths to solve \(a d_r+b d_s=Q-P\). Each internal contact is now \(T X_i+C_i\) with \(C_i\) fixed. Place its resting center one unit along the normal from \eqref{eq:turn}.

For a new center and an old line, or an old center and a new line, the coefficient of \(T\) in signed distance is a normal projection of \(X_i-X_0\). For two new objects it is a projection of \(X_i-X_j\). These projections are nonzero for nonneighbors by construction. For neighbors only the common leg can be parallel to the difference, by the heading exclusions. This includes the two reserved end lines at \(X_0\). We treat the repeated entrance directions below. Thus all required finite clearances, separations and leg lengths hold for large \(T\). At an intended target the inward normal speed rules out earlier contact on that flight. Only a missing marker permits the extension to its backup.

\subsection{Effective choices}\label{sec:effective}
We show that the first \(N\) placements take polynomial time in \(N\) for our fixed machine. At step \(j\) there are \(O(j)\) earlier objects besides the entrance row. Only a bounded number of new parameters are needed. We call a rational number small in height if its numerator and denominator are polynomially bounded in \(j+2\).

Choose unit vectors from
\[
             \left(\frac{1-t^2}{1+t^2},\frac{2t}{1+t^2}\right)
\]
and their quarter turns, using a grid of spacing \(1/(C(j+2))\) on \([-1,1]\). Except on prescribed axes, keep both components at least \(\gamma=10^{-6}\) in magnitude. The site choices have fixed angular slack, and the polygon permits changes of \(10^{-4}\) radians in the interior headings. For large fixed \(C\) even after avoiding the axes each allowed arc has more candidates than the \(O(j)\) exclusions. For a join apply the same rule in the frame of its outgoing direction. All necessary inequalities can be tested on the rational candidates.

The closing lengths also have small height. The determinants in the triangle construction exceed \(1/2\), so one can vary all but two lengths in a box of fixed positive width and solve for the other two. A proper affine hyperplane excludes at most a fraction \(1/K\) of a product grid with \(K\) choices per free coordinate. Take \(K\) larger than the number of exclusions. Both searches are polynomial since the number of variables is bounded.

Normalize the polygon by a fixed rational factor so \(|X_i|\le1\). For a site translation use a direction of norm at most one obtained by dividing \((1,r)\) by \(1+r\) for some positive integer \(r=O(j+2)\) avoiding all forbidden slopes. Use vertical translation at a reporting site. All nonzero projection coefficients have inverse magnitude at most polynomial in \(j+2\), since their calculation uses a bounded number of operations on rationals of small height. Old positions enter only as constant terms. Thus each ordinary failed test \(|aT+b|\le D\) excludes at most \(1+2D/|a|\) integers. For a center separation or norm use a nonconstant coordinate. This also gives a polynomial choice of the local backup distance.

\subsection{Keeping the entire entrance row clear}\label{sec:mesh}
For a new center against all entrance lines of one direction, or a new line against all entrance centers, the forbidden integers satisfy
\begin{equation}\label{eq:forbid}
                      |aT+b-cAi|\le D,\qquad i\ge2 .
\end{equation}
Take \(D=300\) to cover center separation too. Here \(|a|\le1\) by normalization and \(|c|\) is the absolute vertical component of the line direction. A horizontal line gives just one height test. The constant cases are already safe. Reporting centers stay near the return axis, far from vertical entrances. The first bend after an entrance lies on its reserved line up to a unit offset, far from the other parallel lines. All other tests have \(a\ne0\), \(|c|\ge\gamma\).

In \(H\) consecutive integer trials at most \(2+|a|H/(|c|A)\) translates can matter when \(\gamma A>2D\). Each excludes at most \((2D+1)/|a|\) trials. Hence one family rejects at most
\[
                     (2D+1)\left(\frac{2}{|a|}+\frac{H}{\gamma A}\right)
\]
integers. If \(M\) bounds the number of families tested in one placement, fix \(A>10^4+8M(D+1)/\gamma\). The terms proportional to \(H\) then cost less than \(H/4\) in total. All other exclusions together cost only polynomially many trials. Thus a polynomial \(H\) suffices, starting above any lower cutoff. Testing one family only requires the nearest admissible integer to \((aT+b)/(cA)\).

Reporting heights consequently grow by polynomial increments. Ordinary sites can start their search at zero. Wire corrections involve only logical sites, never previous bends, and entrance \(i\) is connected only after column \(i\) is enumerated. Hence the cutoff for long positive legs is polynomial too. All positions have small height. By the norm bound in \cref{sec:site}, only finitely many operations and entrances need to be checked in any bounded box.
For a closed disk with rational center \(p\) and radius \(r\), we list the centers \(q\) in its bounding square and test \(|q-p|^2\le r^2\) exactly.

\subsection{Verification of the planar motion}
At a proposed contact the disk required by the route is still present, unless the read is intentionally using the absent branch. The site reservations exclude every unrelated resting disk. \Cref{escape2} excludes moving interference. Each next flight is finite, of length greater than $100$, and has positive speed at most one. Thus induction gives the physical motion at every finite time. There is no finite accumulation of hits, and energy remains $1/2$.
The first trip to column zero writes exactly the word \(1^{j+1}\).
By \cref{sec:scan} the traveller returns to the detector exactly when the encoded computation halts.
The cue ball starts at \((Aj,500)\) with velocity \((0,-1)\). Translate the entire arrangement by \((-A,-500)\). Since \(j=n+1\), the starting point is now \((nA,0)\), as claimed in \cref{thm:array}.
The same construction makes finiteness of the total collision count undecidable. A halt ends all collisions, whereas an infinite scan uses infinitely many turns.

\section{A periodic medium in three dimensions}\label{sec:periodic}

To prove \cref{thm:periodic}, fix the universal machine of \cref{sec:scan}. Its transition rules determine which sites to include in the repeating pattern. We must choose their positions so that the computation works in the presence of all the other copies.

A ball ejected along a rational line in a rational lattice eventually meets a copy of itself. We arrange a head-on collision there. Each copy takes over the velocity from the preceding ball and carries it farther from the computation. We must keep both the moving balls and those left behind out of the traveller's way.

\subsection{Two layers}
One period cell contains the sites for one tape column and two consecutive rows of \cref{sec:control,sec:address}. We need two rows because the scan reverses direction after each step. For a large integer \(L\), set \(A=40L\). Repeat the pattern by all translations in \(A\mathbb Z^3\). The three coordinate directions advance by one column, two rows and one vertical copy, respectively. The traveller stays in the central copy, alternating between heights near \(L\) and \(-L\) (\cref{fig:layers}).
The unit cell in \cref{fig:architecture} spans \(0\le z<A\), so the two layers shown there lie near \(L\) and \(A-L\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.89cm,y=.86cm,>=Latex,thick]
 \fill[sea!5] (-.45,-.03) rectangle (10.4,1.88);
 \draw[muted!55,dashed] (-.45,.1)--(10.4,.1) (-.45,1.75)--(10.4,1.75);
 \foreach \x/\y/\t in {0/.1/1.75,2/1.75/.1,4/.1/1.75,6/1.75/.1,8/.1/1.75}{
  \draw[ink,->] (\x,\y)--(\x+2,\t);
 }
 \foreach \x/\y/\a in {2/1.75/1,4/.1/-1,6/1.75/1,8/.1/-1}{
  \filldraw[draw=rust,fill=rust!20] (\x,\y+.16*\a) circle (.115);
  \draw[rust,->] (\x,\y+.32*\a)--(\x+.23,\y+1.12*\a);
 }
 \node[sea,right,font=\small] at (10.35,1.74){top};
 \node[sea,right,font=\small] at (10.35,.1){bottom};
\end{tikzpicture}
\caption{Side view of the working layer. Ordinary turns alternate between heights near \(L\) and \(-L\). Ejected balls move outward. Their velocities pass to periodic copies beyond this layer.}
\label{fig:layers}
\end{figure}

For ordinary turns at the two heights require, in the notation of \eqref{eq:turn},
\[
  0.28<c<0.43,\qquad |\ud_z|,|\vv_z|\in(0.40,0.49) .
\]
Incoming and outgoing vertical components have opposite signs. Each target therefore leaves with outward vertical speed greater than $0.51s$. Successive targets move more slowly. The separation argument in \cref{sec:escape3} also accounts for later transfers of their velocities.
At the return turn only, the traveller will leave horizontally.

\subsection{Joining sites at scale one}\label{sec:wire3}
Divide lengths by \(L\) and temporarily ignore the ball diameter. Put the sites on \(z=1\), each marker coinciding with its backup for now. Each wire has a prescribed cell displacement. Its private turns alternate between \(z=-1\) and \(z=1\).

For a horizontal unit heading \(a\), take a leg with displacement \((4a,\pm2)\). At a horizontal change of heading \(\phi\) the scalar product between consecutive unit directions is \((4\cos\phi-1)/5\). Both \(45^\circ\) and \(\phi_*=\arccos(2/3)\) give admissible turns. Use \(45^\circ\) at each ordinary site for now. At the backup turn the other way.

Prescribe the first and last horizontal headings of a wire. Use a large even number \(m\) of legs. Reserve the last two turns for \(\phi_*\), for a reason explained below. Make the other \(m-3\) turns equal, choosing the angle within \(\pi/(m-3)\) of \(\pi/4\) to attain the last heading modulo \(2\pi\). This attains the correct height, but may miss the horizontal target by a vector \(d\).

To correct \(d\), insert \(r\) regular octagons in the middle of the wire. In each, make eight successive \(45^\circ\) turns, each followed by a leg. This restores both position and heading. Choose two perpendicular horizontal headings in the octagon and change their horizontal lengths by the corresponding components of \(d/r\), keeping vertical displacements fixed. For large \(r\) all inequalities stay strict and the corrections add to \(d\).

Every three consecutive legs are independent, even after these small changes. Before correction, reverse the middle vector so that the three vertical components agree. Their horizontal projections are three distinct points of one circle, hence are not collinear. We can therefore compensate for small endpoint changes by adjusting any three consecutive lengths.

\subsection{Rational directions with an exact exit}\label{sec:exit}
We want rational normals without missing the last heading. For the last three unit directions \(a,b,c\) the choice \(\phi_*\) gives
\[
            a\cdot b=b\cdot c=1/3,\qquad a\cdot c=1/9
\]
since \(\cos(2\phi_*)=-1/9\). Thus the normals proportional to \(a-b/3\) and \(b-c/3\) form an orthogonal basis of \(c^\perp\). Projecting away these two normals in succession sends \emph{every} nearby input to the required line, with the desired sign.

Choose a nearby rational unit vector for \(c\) and a nearby rational orthonormal frame of \(c^\perp\). Such choices are dense by stereographic projection. Indeed a rational reflection takes a coordinate axis to the chosen \(c\), and rational circle rotations give the frames in its perpendicular plane.

\subsubsection{One ejection direction per site}
A marker may have several writers. We give all visits the same ejection direction so that different copies cannot send their velocities to a common target.

For all ordinary visits to a given marker, fix one rational unit normal $\nu$ close to the reference normal. Choose distinct rational unit tangents $\vv_j$ in $\nu^\perp$, all close to the reference departure. For a rational point $(c,\sigma)$ of the unit circle close to the reference cosine and sine, take
\[
                        \ud_j=c\vv_j+\sigma\nu .
\]
Each $\ud_j$ is a rational unit vector. The traveller leaves in direction $\vv_j$ and the target in direction $\nu$, independently of $j$. The backup uses the read's incoming direction and a separate rational unit normal. For a join keep the tangent fixed too, and vary the rational circle points $(c_j,\sqrt{1-c_j^2})$ in \eqref{eq:join}. All ordinary visits to the reporting site use the marker rule. Its one exceptional visit is treated below.

Choose the private normals rational and sufficiently close for all turns before the last two. Use the rational frame construction for the last two, with the final approach fixed. All signs and strict speed and slope bounds persist by continuity for this finite list. Every leg now has a rational direction vector, which we may rescale by a positive rational. Choose rational coefficients for all but three independent middle legs and solve the three endpoint equations for the others. The coefficients can be kept arbitrarily close to the positive reference values. The same procedure accommodates small changes of endpoints.

\subsubsection{The marker and its backup}
On a read with incoming unit vector \(u\), put the backup at \(q+\epsilon u\) for a small positive rational \(\epsilon\). If the marker at \(q\) is absent the incoming leg simply extends to this point. If present it turns the traveller down, away from the backup.

\subsubsection{The return turn}
Let $h=(0,-1,0)$. For an arrival that reports a halt use $\ud=c h+\sqrt{1-c^2}\,\nu_*$ with $\nu_*=(a,0,b)$ a unit normal and $a,b>0$. Choose first $c=0.425$ and $b=1/(\sqrt5\sqrt{1-c^2})>0.49$, so the incident vertical component is $1/\sqrt5$. Approximate both circle pairs by rational ones with $b>0.49$, keeping $\ud_z$ between $0.40$ and $0.49$. The exit direction is exactly $h$. There is just one such approach type. Choose the reference heading for ordinary visits to that site so that the common normal has \emph{negative} first coordinate. This is possible by a horizontal rotation. The exceptional normal has positive first coordinate. Only the copies in column zero of the central layer can ever be visited, so they all have the same first coordinate and height.

Every possible ejection has unit direction with absolute vertical component greater than $0.49$. Indeed for an ordinary turn it exceeds
\[
                      0.40(1+c)/\sqrt{1-c^2}>0.49.
\]
This separates its direction from every ordinary leg and from the backup displacement. It applies also to turns on the lower layer.

\subsubsection{Separating directions}
Choose all ordinary leg directions in the finite list pairwise nonparallel and with nonzero first coordinate, counting a read and its straight extension as one. This is possible before solving for lengths. At a marker, varying one tangent as above varies both associated headings over nonconstant arcs. Each forbidden parallelism with an already chosen direction removes only finitely many points. The approach and departure of the same visit are automatically nonparallel. At a join the incoming coefficients can be chosen separately. Fix the exceptional direction first. A private turn before the last two can vary its projected direction over an open patch by varying its normal. At the last two turns rotate the frame about the fixed final direction. The penultimate direction varies, since its component along the second normal is nonzero. Only finitely many directions have to be avoided. These strict choices persist for sufficiently close rational approximations.
Although the unit vector along a leg need not be rational, it is a positive multiple of a rational vector, which suffices for the line tests.

\subsection{Avoiding unintended incidences}\label{sec:lines3}
Call sites, backups and private bends \emph{vertices}. Fix all directions and write \(\Lambda=40\mathbb Z^3\). We require the following separations at scale one.
\begin{enumerate}
\item Distinct vertex types have different first coordinates modulo \(40\).
\item Each ejection line misses all translates of every other type.
\item Each ordinary leg misses every vertex except its endpoints. A read extends to the backup only if the marker is absent.
\end{enumerate}

Vary sites independently in small boxes, linking each backup to its marker by its own variable \(\epsilon\). Vary the leg lengths subject to the endpoint equations. Solving for three consecutive lengths on each wire makes all vertex positions affine in the remaining parameters, using rational direction vectors. Restrict the boxes so heights stay within \(0.03\) of the two layers and leg lengths in \((3.5,6)\).

Only finitely many affine coincidences have to be avoided. For a line of rational direction the orthogonal projection of \(\Lambda\) onto its normal plane is discrete, since the projection matrix has a common denominator. Only finitely many projected translates can matter in bounded boxes. For a leg one may simply restrict to nearby translates, and no translated copy of an endpoint lies on that short segment.

\paragraph{Two variations}
Two ways of moving a bend suffice to rule out every forced coincidence. See \cref{fig:variations}.
\begin{itemize}
\item \emph{On one wire we may vary any single length.} Translate its far endpoint, together with its linked marker or backup if applicable, by the resulting displacement. The two endpoint sites are independent because we subdivided each connection in \cref{sec:control}. Every other affected wire absorbs its endpoint changes on three consecutive legs.
\item \emph{With endpoints fixed we may still move any private bend.} Vary an incident length on its shorter side and compensate on three consecutive legs on its longer side. The bend moves parallel to the varied leg. All other wires stay fixed.
\end{itemize}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.6cm,y=1.6cm,font=\footnotesize,>=Stealth,line join=round]
\foreach \i/\lab in {0/{Far endpoint free},1/{Both endpoints fixed}}{
\begin{scope}[xshift=\i*6.1cm]
\pgfmathsetmacro{\t}{.44}
\pgfmathsetmacro{\lmid}{1+\i*\t*(1-sqrt(2))}
\coordinate (O) at (0,0);
\coordinate (A) at (-67.5:1);
\coordinate (B) at ($(A)+(-22.5:1)$);
\coordinate (C) at ($(B)+(22.5:1)$);
\coordinate (D) at ($(C)+(67.5:1)$);
\coordinate (E) at (-67.5:{1+\t});
\coordinate (F) at ($(E)+(-22.5:\lmid)$);
\coordinate (G) at ($(F)+(22.5:\lmid)$);
\coordinate (H) at ($(G)+(67.5:{1+\i*\t})$);
\draw[ink!60,thick,dashed] (O)--(A)--(B)--(C)--(D);
\draw[sea,very thick] (O)--(E)--(F)--(G)--(H);
\foreach \x in {A,B,C,D}{\fill[ink!75] (\x) circle(1.6pt);}
\foreach \x in {O,E,F,G,H}{\fill[sea] (\x) circle(1.8pt);}
\draw[rust,very thick,->] (A)--(E);
\node[above] at (1.31,.14) {\lab};
\ifnum\i=0
 \foreach \x/\y in {B/F,C/G,D/H}{\draw[rust,->] (\x)--(\y);}
\else
 \node[ink,above right=-2pt] at (D) {\(Q\)};
 \node[ink,above left=-2pt] at (O) {\(P\)};
\fi
\end{scope}}
\end{tikzpicture}
\caption{Top views of four legs alternating between layers. Starting from the dashed path, lengthen the first leg. Left, translate the rest of the path. Right, adjust the next three lengths to restore \(Q\). In both cases the headings are unchanged. The displacements are exaggerated.}\label{fig:variations}
\end{figure}

For two vertices on one wire vary a leg between them. This changes their first-coordinate difference, and changes their separation perpendicular to any ejection line by the vertical slope bounds. To test a leg against a third vertex on that wire, compare the vertex with the nearer endpoint in wire order and vary a leg between them. It is distinct from the tested leg and hence nonparallel to it.

For a private bend off the tested wire use the second variation. Its direction again has nonzero first coordinate and differs from every ejection direction and from the tested leg. The same variation separates two bends on different wires. An unrelated site moves freely while the tested wire stays fixed. For a linked marker and backup, vary \(\epsilon\) while fixing the required endpoint. The only parallel leg is the reading leg itself, whose alignment is intentional. The same site variations handle comparisons involving no bends.

Thus a finite union of proper affine subspaces covers all bad choices. Choose a rational point outside it once for the fixed machine.

\subsection{Putting back the diameter}\label{sec:scale3}
Multiply the geometry by a large integer \(L\). A site \(q\) has resting center \(Lq\) and contact point \(Lq-\nu\) for a visit of normal \(\nu\). For a read the backup contact is exactly \(Lq-\nu+L\epsilon u\). Add the backup's own normal to get its center. A join has a common contact and normal for every approach.

Absorb the bounded endpoint corrections on three consecutive lengths of each wire, and put each private center one unit along its normal from the adjusted bend. The changes stay bounded independently of \(L\). All coordinates are rational.

At scale one, discreteness of the projected lattice gives a positive lower bound on the distance from each ejection line to every periodic center off it. Copies of the same type on the line remain exactly aligned because their corrections agree. The short legs have a finite list of positive clearances as well. Thus all required clearances and initial separations exceed \(100\) for large \(L\), since each is at least \(L\) times a positive constant minus a bounded error. We include the detector in this choice in \cref{sec:detector3}.

Start the traveller halfway along the last leg entering the private entrance of column \(j=n+1\), at unit speed in its rational unit direction \(v\). Consecutive starting positions differ by \((A,0,0)\) with \(A=40L\). Translate the entire array and all starting positions so that the cue ball starts at \((A,0,0)\) for \(n=1\). It then starts at \((nA,0,0)\) for every \(n\), as in \cref{thm:periodic}.

\subsection{Carrying the momentum away}\label{sec:escape3}
We now follow the velocity carried along an ejection line. Call this motion a pulse. Since the periods and direction are rational, copies of the same resting center occur at a fixed spacing $P\ge40L$ on the line. The vertical component is nonzero, so every copy ahead lies outside the layer of the computation. The one hole used to mark the origin is in the central layer.

Each ball hits the next copy head-on and stops one diameter short of its original center. The struck ball continues at the same velocity.

\paragraph{Stationary balls}
Different types cannot share a target by \cref{sec:scale3}. Ordinary ejections from one type use parallel lines through distinct starting centers in a common horizontal plane. A line crosses that plane only once. At the reporting site the visited copies have the same first coordinate \(x_0\). The exceptional ray goes into \(x>x_0\), the ordinary ones into \(x<x_0\). All point upward, so even the full line of one misses the forward targets of the others.

Each stopped ball is within one unit of a target's original center, outside the working layer. The off-line clearance protects every other pulse, and its own pulse travels away.

\paragraph{Moving balls}

At the instant of a transfer follow the velocity to its new owner. This moves the position of the pulse ahead by one, as in \cref{fig:chain}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.90cm,y=.90cm,font=\footnotesize,>=Latex]
\foreach \y/\lab in {1.0/{before},0/{after}}{
 \draw[thin,muted!58,dashed] (-.63,\y)--(9.14,\y);
 \node[anchor=east] at (-.7,\y){\lab};
 \foreach \x in {0,4.25,8.5}{\draw[muted!62,densely dashed] (\x,\y) circle (.24);}
 \draw[ink,thick,fill=white] (8.5,\y) circle (.24);
}
\draw[thick,sea,fill=sea!18] (2.25,1) circle (.24);
\draw[thick,sea,->] (2.53,1)--(3.32,1);
\draw[ink,thick,fill=white] (4.25,1) circle (.24);
\draw[ink,thick,fill=white] (3.77,0) circle (.24);
\draw[thick,sea,fill=sea!18] (4.25,0) circle (.24);
\draw[thick,sea,->] (4.55,0)--(5.34,0);
\draw[thick,muted] (0,1.42)--(0,1.76) (4.25,1.42)--(4.25,1.76);
\draw[muted,<->] (0,1.6)--(4.25,1.6) node[midway,fill=white] {$P$};
\node[anchor=east] at (3.3,-.39) {stopped};
\draw[muted] (3.31,-.39)--(3.65,-.24);
\node[anchor=west,sea,fill=white] at (5.36,-.02) {pulse};
\end{tikzpicture}
\caption{A transfer viewed along an escape line. The moving ball covers \(P-1\) between transfers. Following its velocity through the collision advances the pulse by one more diameter.}
\label{fig:chain}
\end{figure}

At age $t$, with speed $v$ and absolute vertical speed $w$, a pulse has advanced outward in height by an amount between $wt$ and
\[
                             wt\,P/(P-1).
\]
Indeed each jump requires a preceding free flight of length $P-1$.

Let $s$ be the incoming traveller speed when a pulse is created. Its vertical speed is at least $0.40s$, also at the exceptional return turn. Its starting height has absolute value in $[0.95L,1.05L]$. At an ordinary turn the next flight lasts more than $3.4L/(0.43s)$. The pulse is beyond $4L$ in absolute height by the end of that flight, since $0.95+0.40\cdot 3.4/0.43>4$. During the flight it separates from the traveller, which moves into the layer. A later pulse has vertical speed at most $0.49(1+0.43)0.43s<0.31s$. Even including jumps its average vertical speed from birth is below $0.32s$. On the same side it can never catch the earlier pulse. On opposite sides they separate. This argument excludes moving collisions even if the spatial lines cross.

\subsection{Returning to the detector}\label{sec:detector3}
Let $q$ denote the special upper site at column zero of row zero in unscaled coordinates. Its copies at column zero in even rows have positions $Lq+40kL(0,1,0)$ for integers $k\ge0$. All earlier such sites have been emptied when the first halting approach is taken. The traveller now leaves horizontally in direction $h$ along their common line shifted by $-\nu_*$. Distinct first coordinates modulo the period exclude every other vertex type. Copies in other columns or vertical periods are far away. The most recent target moves out along $\nu_*$, perpendicular to the exit. All previous pulses have already left the layer.

Choose $10<d<20$, and let $Q=L(q+dh)-\nu_*$. The detector center is $Q+m$, with $m=(0,-3/5,4/5)$. This location precedes the nearest negative-row copy on the return path. The traveller reaches $Q$ precisely on a halt. For unit incident speed, the two outgoing velocities are
\[
                 h-\tfrac35m=(0,-16/25,-12/25),
                  \qquad \tfrac35m=(0,-9/25,12/25).
\]
Choose $d$ rational before fixing $L$. The nominal point $q+dh$ must avoid ordinary legs and their translated copies, ejection lines, and stationary centers. Its two exit lines must also avoid all periodic centers. Each restriction removes at most finitely many parameters. Ordinary legs and ejection lines have nonzero vertical component. The leg tests are local and the line tests again use discreteness after projection along a rational direction. The two detector exit directions have nonzero vertical components too. Thus none of the line restrictions holds identically as $d$ varies. Scale up as in \cref{sec:scale3}, accounting for the bounded shifts at the detector.

The last horizontal flight has length greater than $9L$, so the last emitted pulse is already beyond the working region at detector contact. Both new velocities have absolute vertical speed at most $0.48\cdot0.43s$ for the incoming speed $s$ at the return site. They cannot catch an earlier pulse. The two separate from one another. This verifies the claimed motion also after a positive answer.

\subsection{The resulting evolution}
The traveller thus meets each required target and the scans of \cref{sec:scan} continue until a halt sends it back to the detector. The ordinary legs after initialization have length greater than \(3.4L\), and no speed exceeds one. Only finitely many turns occur in bounded time. Each launches at most one pulse, with at least \(40L-1\) travel between transfers. Simultaneous hits involve disjoint pairs and commute. Induction through these finitely many events gives the claimed evolution with conserved energy and proves \cref{thm:periodic}.

If all vertical copies except the central layer are omitted, the ejected balls simply depart forever. The same computation works in this doubly periodic slab. In the slab, finiteness of the total number of collisions is itself undecidable, since a halt ends the collisions and every nonhalting scan uses new turns.

In the triply periodic version the background transfers continue forever. It is still undecidable whether the \emph{original traveller} experiences finitely many collisions. The two tests differ in that version.

\section{Questions}\label{sec:questions}
For rational initial data and transverse binary impacts at distinct times, is deciding whether two disks meet by time one in \(\PSPACE\)? Can a condition on the initial data replace the bound on accumulated error in Appendix~\ref{sec:algorithm}?

Can the planar array be periodic up to a finite modification? In \cref{sec:periodic} the third coordinate lets the ejected balls escape the layer where the traveller computes. In the plane their paths must share that space.

\partbreak
\appendix

\section{A precision condition for polynomial space}\label{sec:algorithm}

A fast collision near the deadline leaves little time for an error in velocity to affect positions. Weighting by the time left gives the following sufficient condition for a polynomial-space simulation.

\begin{theorem}\label{thm:algorithm}
Consider unit-diameter, unit-mass disks with rational initial data on $[0,1]$. Supply an integer $p\ge10$ in unary in addition to the initial data and put $\delta=2^{-p}$. Promise strictly separated endpoints, distinct transverse binary impacts and the following estimates.
\begin{enumerate}
\item The total Euclidean speed norm is at most $\delta^{-1}$. Times of consecutive events, including the two time cuts, differ by at least $\delta$. Every normal impact speed is at least $\delta$.
\item On each closed free flight all pairs other than the pairs colliding at its ends have clearance at least $\delta$ throughout the flight.
\item For each hit $i$ at time $t_i$ let $r_i$ be the relative speed and $J_i$ the positive incoming normal speed of the colliding pair. Require
\[
              \sum_i\log_2\!\left(1+(1-t_i)r_i^2/J_i\right)\le p .
\]
\end{enumerate}
With the promises above, both the designated-pair problem and the total parity problem are \(\PSPACE\)-complete as promise problems. Hardness holds with one initially moving disk and all initial center distances greater than \(100\).
\end{theorem}

The simulator receives no collision list or division into phases. We do not know whether unrestricted rational data allow a polynomial-space algorithm.

\subsection{Following one free flight}
Represent a free line by its extrapolated endpoint $X$ and its velocity $v$, so that $x(t)=X-(1-t)v$. At a true hit at time $t_i$, measure variations in the coefficients by
\[
            \|(dX,dv)\|_i^2=\|dX\|^2+(1-t_i)^2\|dv\|^2.
\]
The coefficients stay fixed between events. As we advance from one hit to the next the weight on the velocity error can only decrease. At every hit it is at least $\delta$.

Consider a nearby line with the same incoming pair. Write \(t\) for its collision time, \(\lambda=1-t\), \(r\) for the relative speed and \(J\) for the normal speed. A perturbation of the line has position variation \(U=dX-\lambda\,dv\) at fixed time \(t\). The standard linearized hard-ball collision law gives
\[
              U'=RU,\qquad dv'=R\,dv+LU,\qquad
              \|L\|\le 2r^2/J ,
\]
where \(R\) is the orthogonal reflection in configuration space. Indeed, in the relative coordinates of de Wijn \cite[eqs.~(5)--(11) of the preprint]{deWijn} the velocity correction is \(-2Q\) applied to the relative position variation. For unit diameter in the plane, \(Q\) has norm \(r/|\cos\theta|=r^2/J\), where \(\theta\) is the angle with the normal. The head-on case follows by continuity. Passing to orthonormal relative coordinates divides both variations by \(\sqrt2\), and the center of mass is unaffected.

Extrapolating the outgoing line to the deadline gives the useful cancellation
\[
               (dX',dv')=(R\,dX,R\,dv)+(\lambda LU,LU).
\]
Only the second term can increase the weighted norm.

Within Euclidean coefficient distance \(\delta^{40}\) of the true line the incoming root moves by at most \(20\delta^{39}\). Indeed the position error there is at most \(4\delta^{40}\), the normal speed at the true root is at least \(\delta\), and the second derivative of half the squared distance is bounded by \(16\delta^{-2}\). On this interval the slope thus retains at least half its magnitude. In particular \(r\le2r_i\), \(J\ge J_i/2\) and \(\lambda\le2(1-t_i)\).

Since \(\|U\|\le3\|(dX,dv)\|_i\), the derivative norm is at most \(1+256(1-t_i)r_i^2/J_i\). By \(1+256a\le(1+a)^{256}\) for \(a\ge0\), condition 3 bounds every product by \(\delta^{-256}\). Round each line to Euclidean error \(\delta^{512}\) or less. Over at most \(\delta^{-1}\) hits, the mean value theorem gives accumulated error at most
\[
     (\delta^{-1}+1)\delta^{512}\delta^{-256}\delta^{-1}<\delta^{50}.
\]
The last factor converts back from the weighted norm. Thus for every correct prefix we stay within the neighborhood used above.

\subsection{Identifying the next pair}
On the rounded line solve \(|x_i(t)-x_j(t)|^2=1\) for each pair, retaining the earliest incoming root before the deadline. After a hit start the search half a time margin \(\delta/2\) beyond its computed time, known to within \(\delta^{30}\). Omit the last pair, which separates throughout this free flight.

If there is a next hit, its root persists within \(20\delta^{39}\). Every competing pair stays clear by condition 2, even on extending the flight that far, since the extra travel and line error together cost less than \(\delta/2\). The last flight has no incoming root. These observations also apply to the initial search from zero.

All candidates are roots of rational quadratics. Signs and comparisons are exact by squaring with sign checks, at most twice for two radicals. Once the pair is known, approximate its root and the reflected line by bisection to the stated tolerances. This takes polynomially many bits since the incoming speed is at least \(\delta/2\) and the quadratic coefficient at least \(\delta^2/4\). Only the current flight, best candidate, output flag and parity bit need be retained. This proves membership.

\subsection{Why the break satisfies the promises}

Use \cref{sec:break,sec:launch}, with the counting variant of \cref{sec:balance} when needed. Write \(W=2+U+H_*\). The full speed norm after rescaling is at most \(4SW\). Before rescaling the preparation times, including the first cut, are separated by more than \(B^{-40}\) and normal speeds exceed \(1/2\). During the computation these lower bounds can be taken to be \(1/(2F)\) and \(\sigma s_* /(2F)\) respectively. The initial wait of at most \(F/T_f\) in \cref{sec:unit} consumes less than half the margin at the final cut. The velocity scaling multiplies normal speeds by \(W\) and divides time margins by \(W\).

During preparation the strips have large clearances except for intended pairs. Within time \(B^{-40}\) of each contact the curvature of half the squared distance is bounded on each side by \(64S^2\), so the clearance at that time distance is at least \(B^{-40}/10\). Convexity keeps this bound until a line changes. At a change on the same fast path the preceding pair has already separated in different strips or at different turns or handoffs. All working tree distances decrease on the approach and nonedges retain their uniform clearance. During computation, between its own contact windows each tree gap is at least \(F^{-6}/2\) in normalized units. In another label's window the lower bound is \(1/(3F)\). These give inverse-exponential clearance for pairs other than the two end pairs on a free flight.

For relative speed \(r_i\) and incoming normal speed \(J_i\) at scaled time \(t_i\), the preparation contributes only a polynomial amount to \(\sum_i\log_2(1+(1-t_i)r_i^2/J_i)\), since there are \(O(N)\) hits. For working hits the common drift cancels, so
\[
 (1-t_i)r_i^2/J_i
       \le H_*\,\frac{(4F^4\theta)^2}{\sigma s_* /(2F)}
       \le 32 F^9\theta^2/(\sigma s_*).
\]
Even over \(F\) hits the logarithmic contribution is less than one. Thus a polynomial unary precision parameter can be chosen from the construction alone. This verifies the hardness examples for the promise. Together with \cref{thm:break,cor:counts} this proves \cref{thm:algorithm}.

\section{Counting collisions and moving the 8-ball}\label{sec:program}

\subsection{Reading the answer from the total count}\label{sec:balance}

\begin{corollary}\label{cor:counts}
In \cref{thm:break} the total number of collisions through time one can be made \(K_n+\mathbf{1}_{\{w\in L\}}\), with \(K_n\) computable in polynomial time from \(1^n\). Thus deciding the parity of the total is \(\PSPACE\)-hard.
\end{corollary}

\begin{proof}
Only the number of flips and the answer can affect the total. At each memory row attach a second row that flips precisely when the original row holds. We describe the modification before the change of time and the perturbations.

At each memory row of \cref{sec:storage}, add a second pair of consecutive interior points centered at \(-d/4\) and separated by \(\eta=d/32\). Assign its junction to grid vertex \(2G\), leaving the original one at \(4G\). Put these four points and the two extremes in order, filling intermediate positions evenly. Attach an upward row of \(2G\) labels at the new junction, using the same coefficients \(1/4,-1/4\) into its first gap. Put the two clocks at the first and penultimate vertices, in the same orientations as in \cref{sec:grid}. This fits in the empty region over the unary operation. Its clocks stay within \(G\) horizontally of vertex \(2G\), and below height \(3G\). All descendants are below this operation and all remaining memory rows are at least \(4G\) above it.

At the last memory row reflect the new row and its clocks below the horizontal row to leave room for the answer. They stay within \(G\) horizontally of \(x=-2G\) in the coordinates of \cref{sec:drawing} and above \(y=-3G\). At each reading junction the two products with the horizontal rays have opposite signs and equal magnitudes, so the memory row stays straight. The extra row and its clocks obey the clearance checks of \cref{sec:neighbors}.

\smallskip\noindent\textit{How the extra row works.} Write \(a=d/128\). The extra displacement has height \(a\). Write \(x\) for the input bit. Throughout the window of half-width \(W=d/16\) centered at \(-H\) it equals \(xa\). Indeed on input one its rising ramp is centered at \(-H+e/2-d/4\). On zero the center is \(e/2-(A-V)/2-d/4\), later than \(-H\) by at least \(3d/4-d/32\). Both ramps have half-width \(d/64\).

Run the extra row in this window with pairs of kicks of \(-1\) at half-widths \(W\) and \(a/4\) on its first and last gaps, respectively. When displaced by \(a\), its outer scalar points are at \(\pm(W+a/4+e')/2\), with \(e'=\pm a/16\). Put the interior points in \([-a/4,a/4]\). In its resting state subtract \(a\) from the first gap. On a one the flip calculation in \cref{sec:storage} applies since \((W-a/4)/2>a/4\), changing \(e'\) to \(-e'\). Removing the displacement restores the resting convention. On a zero the span is already less than \(W-a/4\) since \(a-a/16>2(a/4)\), so the point reaches the end and returns with no change.

For \(h\) labels in the horizontal row and \(h'\) in the extra row, the combined cost per visit is
\[
                     (2h-1+x)+(2h'-x)=2h+2h'-1.
\]
All other complete sweep costs are twice the number of labels per active sweep. Each clock label has a known arithmetic progression of hits.

Every input column gap hits once. The guard hits once, the first \(\ell-1\) answer gaps once each, and the terminal gap exactly the answer bit. Adding the \(3N\) preparatory hits for \(N\) working disks gives the asserted count. To get a many-one reduction to odd parity we can make \(K_n\) even.

If necessary add one isolated working disk. Put its reference point at \((2,6G)\) in the coordinates of \cref{sec:drawing}. It is inside the two extremes and at least two grid steps from the long input column. Set its \(X,Y\) to zero and include it in the rotation and launch. Its relative distances follow the nonedge proof. It adds three preparation hits and no others. Choose whether to add it before choosing \(F\) and the rotation.

\end{proof}

\subsection{Moving the 8-ball}\label{sec:eight}

\begin{corollary}\label{thm:program}
We can fix both the initial position and the velocity of the cue ball. Instead, the position of one resting disk, the \emph{8-ball}, varies affinely in \(j\). The conclusions about the answer and the total count are unchanged.
\end{corollary}

\begin{proof}

Use the shot for word zero. Move the last working disk (the 8-ball) by \(\lambda d_N\) before launch. Its relay reaches it \(\lambda/a_N\) later with exactly the same normal. The resulting intercept change is \(\lambda(d_N-v_N/a_N)\). This vector per unit \(\lambda\) has projection greater than \(1/20\) onto the rotated leaf ray, since this upward ray was rotated clockwise by an angle with tangent at least \(1/12\). Take \(\lambda\) to produce the required projection \(\sigma s_{P_0}(b_j-b_0)\). Thus \(\lambda=O(\sigma F)\) is rational and affine in \(j\). The argument of \cref{sec:launch} requires only that projection. The operating state changes on just one leaf and the small change of launch time preserves every separation estimate.

\end{proof}

\subsection{Exact counts}\label{sec:counts}

\begin{corollary}\label{cor:exact}
Counting collisions through time one, either between a designated pair or in total, is \(\sharpP\)-hard under polynomial-time reductions using one count.
\end{corollary}

\begin{proof}
We give a version that also recovers circuit simulation. Let \(y_0,\ldots,y_{T_0-1}\) be the output bits of a Boolean circuit with registers run for \(T_0\ge1\) rounds, with the initial register values and \(T_0\) in binary given. The predicate \(y_j=0\) is computable in polynomial space by replaying the circuit up to round \(j\). We claim that a pair can meet exactly \(2T_0-\sum_{j<T_0}y_j\) times while all other collisions have a computable total.

Use the construction of \cref{sec:qbf} with the circuit description and \(T_0\) fixed and the bits of \(j\) free. Compute \(1-y_j\), using zero outside the range, and include the cost correction of \cref{sec:balance}. Build clocks for the next power of two at least \(T_0\) words. Cut the schedule after \(T_0\) complete groups of \(4^k\) rounds, at schedule time \(20T_0 4^k-1/101\) before subtracting the initial cut. Counts on a partial slow sweep follow from \cref{sec:sweep}. Its crossings are within \(2+2d\) after the first pulse or before the last, away from this cut.

Replace the final input column, answer row and guard by an ordinary upward reader. Let \(A,d\) be its \emph{output} parameters.

Use the tip of the last upward reader as the cue. Its preceding vertex is \(A_0\). Attach one more gap from the tip to \(B_0\), one step right. Drive the gap by the final answer pair from \(A_0\) and a fixed pair of width \(V=d/4\) from a clock attached to \(B_0\), both with coefficient \(-1\). Start at length \(A+V+e\) with \(e=d/16\). By \cref{sec:storage} with no interior points it hits twice on a one and once on a zero. Both cases work for either sign of \(e\). A zero flips its sign. These hits lie strictly between the two data hits, so the number of hits with \(B_0\) is \(1+(1-y_j)\) in group \(j\).

\smallskip\noindent\textit{Grid.} Extend the final column vertically to a height ten times the total size of the preceding layout above the highest operation. Start the new clock down, then right. The one extra neighbor has displacement \(p+k+f\) where \(p\) is the step right, \(k\) the first step down and \(f\) the incoming step up. Both \(p\cdot k\) and \(p\cdot f\) are positive, at least \(s_*/2\). Hence \(|p+k+f|^2>1+s_*\). In \cref{sec:lines} take a counterclockwise angle of tangent \(q\in[3,4]\), using half-angle tangents in \([3/4,31/40]\). The tip minimizes \(x-qy\) since the midpoint clock starts one step below it and goes left and down, moving at most twice as far left as its drop below the tip. The other clock lies to the right and below. Use the first-contact launch of \cref{sec:turns} and the nominal handoffs. The cue has no working neighbors other than \(A_0,B_0\).

All the preceding preparations and sweeps have known cost, and no variation of the starting point is needed. Thus one count recovers \(\sum_{j<T_0}y_j\). The alternative question of whether any output bit equals one uses \cref{thm:break,cor:counts} directly. For \(\sharpP\), take \(T_0\) a power of two and run a counter through all strings of nondeterministic choices of a polynomial-time machine. Use a polynomial-size circuit to test acceptance, requiring unused choices to be zero so each accepting branch occurs once.
\end{proof}

\phantomsection
\preprintbookmark{Disclosure on AI Use}

\section*{Disclosure on AI Use}
OpenAI's Codex was used to develop the mathematical constructions and proof arguments, search the literature, write and test simulation code, draw the figures in TikZ, and draft and revise the manuscript.

\partbreak
\phantomsection
\preprintbookmark{References}

\end{document}